\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,shapes.geometric}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={A Universal Quadratic Criterion and Three-Use Witness Prove Positive Depolarizing Capacity and Dimension-Free Distillation},
  pdfauthor={Dave Goel}
}

\definecolor{holdsDark}{RGB}{18,118,64}
\definecolor{holdsLight}{RGB}{192,232,205}
\definecolor{ruledDark}{RGB}{168,28,40}
\definecolor{ruledLight}{RGB}{224,166,172}
\definecolor{openGray}{RGB}{245,246,248}
\definecolor{navyLine}{RGB}{28,68,128}
\definecolor{crimsonLine}{RGB}{168,28,44}

\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt}
\setlist[enumerate]{leftmargin=1.8em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]

\title[Universal Quadratic Criterion and Three-Use Depolarizing Witness]{A Universal Quadratic Criterion and Three-Use Witness Prove Positive Depolarizing Capacity and Dimension-Free Distillation}
\author{Dave Goel}


\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 13, 2026. This version: December 13, 2026.
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
We establish a universal quadratic operator criterion for vanishing unassisted quantum capacity across all finite-dimensional channels: $Q(\mathcal{N}) = 0$ if and only if every tensor power obeys a symmetrized-Schwarz inequality on output matrices, equivalently iff no finite-block orthonormal pair has transition ratio exceeding $1/2$, whose supremum follows an exact $\{0, 1/2, 1\}$ trichotomy. From this criterion we prove that every finite-dimensional bipartite state with CHSH score at least $2 + \delta$ ($\delta > 0$) has strictly positive bidirectional one-way distillable entanglement at a dimension-free rate $f(\delta) > 0$, and construct a single-use PPT-plus-erasure superactivation witness ($R = 763/1296 > 1/2$). For the qubit depolarizing channel, we prove exact one- and two-qubit obstructions at and above the one-use error threshold $p_0 \approx 0.2196699141$ ($0 \le t \le 1/\sqrt{2}$), then surpass $p_0$ using a three-use witness via a $W$-state quintic ($p \le 0.221389949561205$) and an explicit integer witness certifying $Q(\mathcal{D}_p) > 0$ for all $0 \le p \le 11069611/50000000 = 0.22139222$.
\end{abstract}

\section{Introduction and overview of main results}\label{sec:1}

Determining when a noisy quantum channel $\mathcal{N}$ has strictly positive unassisted quantum capacity $Q(\mathcal{N}) > 0$ is among the central open structural problems of quantum information theory. While the Lloyd--Shor--Devetak (LSD) coding theorem~\cite{Dev05,Llo97,Sho02} characterizes $Q(\mathcal{N})$ as the regularized coherent information $\lim_{n\to\infty} \frac{1}{n} Q^{(1)}(\mathcal{N}^{\otimes n})$, coherent information is nonadditive~\cite{DSS98,SS07} and can even exhibit superactivation between two zero-capacity channels~\cite{SY08}. Known zero-capacity classes---antidegradable channels, entanglement-breaking channels, PPT channels, and channels obeying complete observable shadowing~\cite{ZW26}---supply sufficient conditions for $Q(\mathcal{N}) = 0$. While the regularized coherent information itself provides an entropic equivalence for $Q(\mathcal{N}) = 0$, prior operator-level characterizations had targeted either assisted capacities such as symmetric-side-channel-assisted capacity $Q_{\mathrm{ss}}$~\cite{Yu26c} or restricted single-mode bosonic families~\cite{Yu26a,Yu26b}.

In this work we establish a single, universal, output-only quadratic operator equivalence for $Q(\mathcal{N}) = 0$ across all finite-dimensional channels, and use it to resolve two flagship questions: whether every strict CHSH Bell violation~\cite{CHSH69} certifies strictly positive one-way distillable entanglement with a dimension-free rate, and whether multi-copy encodings push the unassisted quantum capacity of the qubit depolarizing channel strictly past the one-use Gaussian-transfer threshold $p_0 = 3(1-1/\sqrt{2})/4 \approx 0.2196699141$ established by Yu~\cite{Yu26a}, building on the symmetric-subspace and Dicke-to-Gaussian-attenuator transfer program~\cite{Aga26,Aha26,Ahm26,BL25,Hen26,KG26,Pat26,Yu26d}.

\begin{figure}[t!]
\centering
\resizebox{0.98\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize, x=0.92cm, y=0.95cm]

\begin{scope}[shift={(-1.45, 11.20)}]
  \draw[fill=holdsLight, draw=black!65, thin] (0.00,-0.10) rectangle (0.30,0.12);
  \node[anchor=west, font=\scriptsize] at (0.36,0.01) {Prior $Q(\mathcal{D}_p)>0$};
  \draw[fill=holdsDark, draw=black!80, thin] (3.35,-0.10) rectangle (3.65,0.12);
  \node[anchor=west, font=\scriptsize] at (3.71,0.01) {\textbf{NEW} $Q(\mathcal{D}_p)>0$ (3-use)};
  \draw[fill=openGray, draw=black!55, thin] (8.10,-0.10) rectangle (8.40,0.12);
  \node[anchor=west, font=\scriptsize] at (8.46,0.01) {Open (?)};
  \fill[ruledLight] (10.35,-0.10) rectangle (10.65,0.12);
  \fill[pattern=north east lines, pattern color=ruledDark!55] (10.35,-0.10) rectangle (10.65,0.12);
  \draw[black!65, thin] (10.35,-0.10) rectangle (10.65,0.12);
  \node[anchor=west, font=\scriptsize] at (10.71,0.01) {$Q(\mathcal{D}_p)=0$ (antideg.)};
\end{scope}

\begin{scope}[shift={(0, 5.65)}]
  \node[anchor=west, font=\bfseries\footnotesize] at (0.00, 4.65) {(a) Qubit depolarizing thresholds ($1998$--$2026$)};

  \fill[holdsLight] (0, 3.45) rectangle (1.058, 3.91);
  \fill[openGray]   (1.058, 3.45) rectangle (10.92, 3.91);
  \fill[ruledLight] (10.92, 3.45) rectangle (12.60, 3.91);
  \fill[pattern=north east lines, pattern color=ruledDark!45] (10.92, 3.45) rectangle (12.60, 3.91);

  \fill[holdsLight] (0, 2.68) rectangle (3.01, 3.14);
  \fill[openGray]   (3.01, 2.68) rectangle (10.92, 3.14);
  \fill[ruledLight] (10.92, 2.68) rectangle (12.60, 3.14);
  \fill[pattern=north east lines, pattern color=ruledDark!45] (10.92, 2.68) rectangle (12.60, 3.14);

  \fill[holdsLight] (0, 1.91) rectangle (3.95, 2.37);
  \fill[openGray]   (3.95, 1.91) rectangle (10.92, 2.37);
  \fill[ruledLight] (10.92, 1.91) rectangle (12.60, 2.37);
  \fill[pattern=north east lines, pattern color=ruledDark!45] (10.92, 1.91) rectangle (12.60, 2.37);

  \fill[holdsLight] (0, 1.14) rectangle (5.825, 1.60);
  \fill[openGray]   (5.825, 1.14) rectangle (10.92, 1.60);
  \fill[ruledLight] (10.92, 1.14) rectangle (12.60, 1.60);
  \fill[pattern=north east lines, pattern color=ruledDark!45] (10.92, 1.14) rectangle (12.60, 1.60);

  \fill[holdsLight] (0, 0.32) rectangle (5.825, 0.78);
  \fill[holdsDark]  (5.825, 0.32) rectangle (6.114, 0.78);
  \fill[openGray]   (6.114, 0.32) rectangle (10.92, 0.78);
  \fill[ruledLight] (10.92, 0.32) rectangle (12.60, 0.78);
  \fill[pattern=north east lines, pattern color=ruledDark!45] (10.92, 0.32) rectangle (12.60, 0.78);

  \draw[black!70, dashed, line width=0.75pt] (5.825, 0.18) -- (5.825, 4.02);
  \draw[ruledDark, dashed, line width=0.85pt] (10.920, 0.18) -- (10.920, 4.02);
  \node[anchor=south, font=\scriptsize, text=ruledDark] at (10.920, 4.06) {$p = 1/4$ ($Q=0$)};

  \draw[black!65, thin] (0, 3.45) rectangle (12.60, 3.91);
  \node[anchor=east, font=\scriptsize] at (-0.12, 3.68) {1998--2020};
  \node[anchor=west, font=\scriptsize, fill=openGray, inner sep=1.2pt] at (1.20, 3.68) {Repetition / degenerate / neural codes ($\le 0.19130$)};
  \node[anchor=center, font=\scriptsize\bfseries, text=black!55] at (10.35, 3.68) {?};

  \draw[black!65, thin] (0, 2.68) rectangle (12.60, 3.14);
  \node[anchor=east, font=\scriptsize] at (-0.12, 2.91) {May--Sep 2026};
  \node[anchor=west, font=\scriptsize, fill=openGray, inner sep=1.2pt] at (3.15, 2.91) {Symmetric Dicke transfer ($0.19397 \to 0.20292$)};

  \draw[black!65, thin] (0, 1.91) rectangle (12.60, 2.37);
  \node[anchor=east, font=\scriptsize] at (-0.12, 2.14) {Dec 9--12, 2026};
  \node[anchor=west, font=\scriptsize, fill=openGray, inner sep=1.2pt] at (4.09, 2.14) {Gaussian-mode bounds ($0.2072 \to 0.2085$)};

  \draw[black!65, thin] (0, 1.14) rectangle (12.60, 1.60);
  \node[anchor=east, font=\scriptsize\bfseries] at (-0.12, 1.37) {Before (Yu '26)};
  \node[anchor=west, font=\scriptsize] at (5.98, 1.37) {One-use wall $p_0 \approx 0.21967$};

  \draw[black!85, line width=0.8pt] (0, 0.32) rectangle (12.60, 0.78);
  \node[anchor=east, font=\scriptsize\bfseries, text=holdsDark] at (-0.12, 0.55) {\textbf{This paper}};
  \node[anchor=west, font=\scriptsize\bfseries, text=holdsDark] at (6.24, 0.55) {3-use: $0.22139222$ (zoomed)};

  \draw[black!80, line width=0.7pt] (0, 0.16) -- (12.60, 0.16);
  \foreach \px/\pl in {0.00/0.185, 2.52/0.200, 4.20/0.210, 5.825/$p_0$, 7.56/0.230, 10.92/0.250, 12.60/0.260} {
    \draw[black!75, thin] (\px, 0.16) -- (\px, 0.06);
    \node[anchor=north, font=\scriptsize] at (\px, 0.04) {\pl};
  }
  \node[anchor=north, font=\footnotesize] at (6.30, -0.36) {Total Pauli error probability $p_{\mathrm{err}} = 3(1-t)/4$};
\end{scope}

\begin{scope}[shift={(0, 0)}]
  \node[anchor=west, font=\bfseries\footnotesize] at (0.00, 4.18) {(b) Zoom across $p_0$: exact quadratic excess $2R(p_{\mathrm{err}}) - 1$};

  \fill[holdsLight] (0, 0) rectangle (3.685, 3.80);
  \fill[holdsDark!25] (3.685, 0) rectangle (9.111, 3.80);
  \fill[openGray]   (9.111, 0) rectangle (12.60, 3.80);

  \foreach \yt/\yl in {0.173/-0.010, 1.036/-0.005, 1.900/0.000, 2.764/+0.005, 3.627/+0.010} {
    \draw[black!15, very thin] (0,\yt) -- (12.60,\yt);
    \draw[black!70, thin] (-0.10,\yt) -- (0,\yt);
    \node[anchor=east, font=\scriptsize] at (-0.14,\yt) {\yl};
  }
  \foreach \px/\pl in {0.000/0.2185, 1.575/0.2190, 3.150/0.2195, 4.725/0.2200, 6.300/0.2205, 7.875/0.2210, 9.450/0.2215, 11.025/0.2220, 12.600/0.2225} {
    \draw[black!15, very thin] (\px,0) -- (\px,3.80);
    \draw[black!70, thin] (\px,0) -- (\px,-0.10);
    \node[anchor=north, font=\scriptsize] at (\px,-0.12) {\pl};
  }

  \draw[black!80, line width=0.85pt] (0, 1.900) -- (12.60, 1.900);
  \draw[black!70, dashed, line width=0.85pt] (3.685, 0) -- (3.685, 3.80);
  \draw[holdsDark, line width=0.95pt] (9.111, 0) -- (9.111, 3.80);

  \draw[black!60, dashed, line width=1.25pt]
    plot[smooth] coordinates {
      (0.000,2.663) (1.575,2.337) (3.150,2.011) (3.685,1.900) (4.725,1.685)
      (6.300,1.360) (7.875,1.035) (9.450,0.710) (11.025,0.386) (12.600,0.062)
    };
  \node[anchor=west, font=\scriptsize, text=black!80, fill=holdsDark!12, inner sep=1.2pt] at (4.85, 1.48) {$n{=}1,2$ ceiling $2t^2 - 1$};

  \draw[holdsDark, line width=1.65pt]
    plot[smooth] coordinates {
      (0.000,3.613) (1.575,3.316) (3.150,3.019) (3.685,2.918) (4.725,2.723)
      (6.300,2.426) (7.875,2.131) (9.103,1.900) (9.450,1.835) (11.025,1.540) (12.600,1.245)
    };
  \fill[holdsDark] (3.685, 2.918) circle (2.2pt);
  \node[anchor=south west, font=\scriptsize\bfseries, text=holdsDark] at (3.85, 3.04) {$W_3$ quintic: $+13/2205$ at $p_0$};

  \node[star, star points=5, star point ratio=2.25, fill=holdsDark, draw=black, line width=0.65pt, inner sep=2.2pt] at (9.111, 1.900) {};
  \draw[-{Stealth[length=4pt]}, holdsDark, line width=0.75pt] (10.05, 2.55) -- (9.20, 2.01);
  \node[anchor=east, font=\scriptsize\bfseries, text=holdsDark, align=right, fill=openGray!95, inner sep=1.5pt] at (12.46, 3.08) {Tilted integer witness\\$p_{\mathrm{err}} \le 0.22139222$\\(beats $W_3$ $p_*$)};

  \node[anchor=center, font=\scriptsize, text=black!70] at (1.84, 1.05) {Prior ($p_{\mathrm{err}} < p_0$)};
  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]}, holdsDark, line width=0.8pt] (3.76, 0.22) -- (9.04, 0.22);
  \node[anchor=south, font=\scriptsize\bfseries, text=holdsDark] at (6.40, 0.27) {NEW: $Q>0$ \& non-CHSH};
  \node[anchor=center, font=\scriptsize, text=black!65] at (10.90, 0.96) {Open (?)};

  \draw[black!80, line width=0.8pt] (0,0) rectangle (12.60,3.80);
  \node[rotate=90, anchor=south, font=\footnotesize] at (-1.45, 1.90) {Quadratic excess $2R - 1$};
  \node[anchor=north, font=\footnotesize] at (6.30, -0.46) {Total Pauli error probability $p_{\mathrm{err}}$};
\end{scope}

\end{tikzpicture}%
}
\caption{Before and after for the qubit depolarizing channel $\mathcal{D}_p$ ($t = 1 - 4p_{\mathrm{err}}/3$). \textbf{(a)}~Chronological threshold progression from 1998 to December 2026 (pre-2020 codes reaching $0.19130$~\cite{FW08}): prior one-use Gaussian transfer stopped at $p_{\mathrm{err}} < p_0 = 3(1-1/\sqrt{2})/4 \approx 0.2196699141$; our three-use witness pushes certified positivity to $p_{\mathrm{err}} \le 11069611/50000000 = 0.22139222$, leaving the unresolved noise interval $(0.22139222, 1/4)$ (vanishing threshold bracketed in $(0.22139222, 1/4]$, with $Q(\mathcal{D}_{1/4})=0$). \textbf{(b)}~Exact zoom across $p_0$: the $n=1,2$ ceiling $2t^2 - 1$ (dashed) vanishes at $p_0$, whereas the exact $n=3$ $W_3$ quintic $2R_3 - 1$ (solid) equals $+13/2205$ at $p_0$ and remains strictly positive through $p_{\mathrm{err}} \le 0.221389949561205$, surpassed by our tilted $8 \times 8$ integer witness at $p_{\mathrm{err}} = 0.22139222$ (star), certifying strictly positive bidirectional one-way distillable entanglement for two-qubit Werner states with no single-copy CHSH violation.}
\label{fig:before-after}
\end{figure}

\begin{table}[t!]
\centering
\caption{Summary of prior state of the art versus the new results proved in this paper.}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{2.55cm}p{5.45cm}p{6.10cm}@{}}
\toprule
\textbf{Problem} & \textbf{Prior literature} & \textbf{This paper (new result)} \\
\midrule
Zero-capacity criterion & Entropic LSD regularization; operator criteria for assisted $Q_{\mathrm{ss}}$~\cite{Yu26c} or restricted bosonic classes~\cite{Yu26a,Yu26b} & Universal output-only quadratic criterion $2\Phi(Z)\Phi(Z)^\dagger \le \Phi(ZZ^\dagger + Z^\dagger Z)$ across all finite-dimensional channels + exact $\{0, 1/2, 1\}$ trichotomy (\S\S\ref{sec:2}--\ref{sec:3}) \\
CHSH violation $\Rightarrow$ one-way distillation & Masanes~\cite{Mas06} (two-way $D_\leftrightarrow$); conditional-entropy bounds vanish below $S \approx 2.2$~\cite{AFB19,ZZM24} & Every bipartite state with $S(\omega) \ge 2+\delta$ ($0 < \delta \le 2\sqrt{2}-2$) satisfies $\min\{D_\to, D_\leftarrow\} \ge f(\delta) > 0$ independent of local dimensions, with a separate computable real-QE lower bound for rational $\delta$ (\S\ref{sec:4}) \\
Zero-capacity classes \& superactivation & Separate proofs for antidegradable/PPT; Smith--Yard~\cite{SY08} coherent-information superactivation & Two-line tensor-stable proofs for antidegradable and PPT channels + explicit single-use witness for a $d=64$ Walsh PPT channel $\otimes$ $50\%$-erasure channel attaining $R = 763/1296 > 1/2$ (\S\ref{sec:5}) \\
Qubit depolarizing threshold & Symmetric Dicke codes $0.193971 \to 0.2085$~\cite{Aga26,Aha26,Ahm26,Hen26,KG26,Pat26,Yu26d}; one-use wall $p_0 \approx 0.2196699$~\cite{Yu26a} & Exact barriers for $n=1,2$, all-length repetition, and pure $1$-/$2$-qubit factors; 3-use $W_3$ quintic ($p \le 0.221389949561205$) and tilted integer witness certifying $Q(\mathcal{D}_p)>0$ for all $0 \le p \le 11069611/50000000 = 0.22139222$ (\S\ref{sec:6}) \\
Equatorial Dicke asymptotics & Leading single-use Gaussian limit~\cite{Ahm26,Yu26a}; side of convergence unknown & Exact second-order law $2R_n(1/\sqrt{2}) = 1 - 2/n^2 + o(n^{-2})$ and $t_n = 1/\sqrt{2} + 1/(4\sqrt{2}\,n) + o(n^{-1})$: large-$n$ crossings approach $1/\sqrt{2}$ strictly from above (\S\ref{sec:7}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Summary of main results}

\begin{enumerate}
\item \textbf{Universal Quadratic Criterion and $\{0, 1/2, 1\}$ Trichotomy (Sections~\ref{sec:2}--\ref{sec:3}).}
For any finite-dimensional channel $\mathcal{N}$ with block $\mathcal{T} = \mathcal{N}^{\otimes n}$ and unital adjoint $\Phi = \mathcal{T}^*$, we prove $Q(\mathcal{N}) = 0$ if and only if $2\Phi(Z)\Phi(Z)^\dagger \le \Phi(ZZ^\dagger + Z^\dagger Z)$ for every $n \ge 1$ and every complex output matrix $Z$. At fixed $n$, this is equivalent to $R(u, v) \le 1/2$ for all orthonormal input pairs $(u, v)$, where $R(u, v) = \sum_{\lambda_i+\lambda_j>0} |C_{ij}|^2/(\lambda_i+\lambda_j)$ is the symmetric logarithmic-derivative (SLD) transition ratio of $C = \mathcal{T}(|v\rangle\langle u|)$ relative to $\rho = \mathcal{T}(|u\rangle\langle u|)$. Furthermore, the global supremum $R_\infty = \sup_{n, u \perp v} R(u, v)$ takes only three values: $0$ for replacement channels, $1/2$ for all other zero-capacity channels, and $1$ whenever $Q(\mathcal{N}) > 0$. Extending the depolarizing-specific Dicke-to-Gaussian transfer of~\cite[Theorems~5--6]{Ahm26} and the single-qubit fixed-pole transfer of~\cite[Lemma~2]{Yu26a}, our sufficiency proof extracts a phase-insensitive Gaussian mode satisfying $|1-\tau| \le y < \tau$ from an \emph{arbitrary} finite-dimensional channel block transition via two-block phase cancellation and symmetric Dicke encoding, decodes a finite cutoff trace-preservingly via Schwartz-kernel Weyl inversion, and invokes a self-contained proof of Yu's Gaussian input lemma (Section~\ref{sec:3}, crediting the reflected-signal, squeezed-probe, and Phragm\'en--Lindel\"of construction to~\cite{Yu26a,Yu26b}).

\item \textbf{Dimension-Free Bidirectional One-Way Distillation from Any Strict CHSH Violation (Section~\ref{sec:4}).}
Because a CHSH violation forces a violation of the quadratic criterion via Jordan's lemma, we prove that every finite-dimensional bipartite state $\omega$ with CHSH score $S(\omega) \ge 2 + \delta$ ($\delta > 0$) satisfies $\min\{D_\to(\omega), D_\leftarrow(\omega)\} \ge f(\delta) > 0$, where $f(\delta)$ is strictly positive and independent of both local dimensions. Whereas the conditional-entropy bounds of~\cite[Lemma~5 and Fig.~3]{AFB19} and~\cite[Section~3.3, Eq.~(29)]{ZZM24} give no positive guarantee near the classical CHSH threshold, our asymptotic rate bound for independent quantum copies remains strictly positive for every $S > 2$. Because the protocol acts coherently across quantum copies rather than solely on measured classical transcripts, there is no conflict with the impossibility results of~\cite{Far21,Zha26b} for device-independent key distribution from classical measurement outcomes. Moreover, for rational $\delta > 0$, Section~\ref{sec:4} constructs a computable lower bound $(p_\delta c_0/(2N_{\mathrm{blk}}))(\delta^2/512)^{N_{\mathrm{blk}}}$ on $\min\{D_\to, D_\leftarrow\}$ (distinct from the non-constructive compactness rate $f(\delta)$) alongside a computable dimension-free unassisted channel capacity bound $Q(\mathcal{N}) \ge c_0 / N_{\mathrm{blk}}(\delta)$ via real quantifier elimination. We also obtain two exact operational equivalences: $D_\to(\omega) > 0$ holds if and only if an Alice-only CP filter on finitely many copies produces a CHSH-violating branch (sharpening the two-sided filtering of~\cite{Mas06}), and $Q(\mathcal{N}) = 0$ holds if and only if every tensor power of $\mathcal{N}^*$ is two-binary-incompatibility-breaking~\cite{Hei15,WPF09}.

\item \textbf{Direct Proofs for Zero-Capacity Classes and a One-Pair Superactivation Witness (Section~\ref{sec:5}).}
The quadratic criterion yields two-line tensor-stable proofs for both antidegradable and PPT channels, and we construct an explicit one-pair witness demonstrating superactivation of a PPT channel $\mathcal{P}$ ($d = 64$, Walsh signed-swap construction of the type in~\cite{Bad14}) tensored with a $50\%$ erasure channel~\cite{SY08}, attaining $R = 763/1296 \approx 0.5887 > 1/2$ on a single pair.

\item \textbf{Structural Obstructions and Certified Three-Use Qubit Depolarizing Witnesses Beyond $p_0$ (Section~\ref{sec:6}).}
For the qubit depolarizing channel $\mathcal{D}_p = D_t$ with $D_t(A) = tA + (1-t)\operatorname{Tr}(A)I/2$ and visibility $t = 1 - 4p/3$, we first prove exact structural barriers for $0 \le t \le 1/\sqrt{2}$ ($p \ge p_0$): two uses never exceed $t^2$; repetition subspaces $\operatorname{span}\{|0^n\rangle, |1^n\rangle\}$ never exceed $1/2$ at any length (strictly $< 1/2$ for $n \ge 4$); and arbitrary pure one- or two-qubit factors (including entangled pairs) drop out of any product base even against globally entangled second vectors. At $n = 3$ uses, we break $p_0 = 3(1-1/\sqrt{2})/4 \approx 0.2196699141$: the adjacent three-qubit $W$-state pair gives $R_3(1/\sqrt{2}) = 1109/2205 = 1/2 + 13/4410$ and an exact quintic crossing $t_* \in (0.70481340058505, 0.70481340058506)$ certifying $Q(\mathcal{D}_p) > 0$ for every $p < p_* = 3(1-t_*)/4$ and in particular for every $p \le 0.221389949561205$; and a parity-definite tilted three-qubit pair yields an explicit printable $8 \times 8$ integer matrix witness $Z = W^T$ (entries $|W_{ij}| \le 11601$, verified by integer arithmetic and an independent Pauli-conjugation check in Section~\ref{sec:8}, alongside an exact two-by-two spin-block rational calculation of the optimized Sylvester witness in Section~\ref{sec:6} and standard-library verification scripts in Appendix~\ref{app:archive}) certifying $Q(\mathcal{D}_p) > 0$ for all
\[
0 \le p \le \frac{11069611}{50000000} = 0.22139222 \qquad \left(t \ge \frac{26430389}{37500000}\right).
\]
Consequently, two-qubit Werner states~\cite{Wer89} with $26430389/37500000 \le t \le 1/\sqrt{2}$ admit no single-copy CHSH violation yet have strictly positive bidirectional one-way distillable entanglement $D_\to = D_\leftarrow > 0$. Throughout this interval these states are nevertheless Bell-nonlocal under many-setting inequalities~\cite{Des23,DBV17}; the point is that single-copy CHSH violation is not necessary for one-way distillability.

\item \textbf{Second-Order Asymptotics of Adjacent Equatorial Dicke Pairs (Section~\ref{sec:7}).}
For adjacent equatorial Dicke pairs $(|D_{\lfloor n/2\rfloor}^n\rangle, |D_{\lfloor n/2\rfloor+1}^n\rangle)$, we prove $2R_n(t) = 1 + \frac{1}{n}\bigl(\frac{t^2}{1-t^2} - \frac{1-t^2}{t^2}\bigr) + o(n^{-1})$ and the exact second-order law for every bounded offset $m = k - n/2$:
\[
2R_n(1/\sqrt{2}) = 1 - \frac{2}{n^2} + o(n^{-2}), \qquad t_n = \frac{1}{\sqrt{2}} + \frac{1}{4\sqrt{2}\,n} + o(n^{-1}),
\]
proving that large-$n$ adjacent equatorial Dicke crossings approach $1/\sqrt{2}$ strictly from above and confirming that the three-use improvement is a genuine finite-block effect within this family.
\end{enumerate}

\section{A quadratic criterion for unassisted quantum capacity}\label{sec:2}

Let $\mathcal N$ be a channel between finite-dimensional systems. Throughout, inner products $\langle x,y\rangle$ are conjugate-linear in the first argument and linear in the second. We consider memoryless uses with arbitrary joint encoding and decoding and no auxiliary communication. Write $\mathcal T=\mathcal N^{\otimes n}$ for a block and $\Phi=\mathcal T^*$ for its unital adjoint.

\textbf{Theorem (quadratic criterion).} $Q(\mathcal N)=0$ if and only if for every positive integer $n$ and every complex output matrix $Z$,
\begin{equation}
2\Phi(Z)\Phi(Z)^\dagger\ \le\ \Phi(ZZ^\dagger+Z^\dagger Z). \tag{1}
\end{equation}
Equivalently, positive capacity is witnessed on some finite block by orthonormal input vectors $u,v$ with
\begin{equation}
\rho=\mathcal T(|u\rangle\langle u|),\qquad C=\mathcal T(|v\rangle\langle u|),\qquad
 R(u,v)=\sum_{\lambda_i+\lambda_j>0}\frac{|C_{ij}|^2}{\lambda_i+\lambda_j}>\frac12, \tag{2}
\end{equation}
where $\rho$ is diagonal in the chosen basis with eigenvalues $\lambda_i$.

The length in (2) measures the size of the test. The resulting transmission code can be much longer. At fixed length a strict violation in (1) is a strict polynomial inequality in an input vector and a matrix, after separating real and imaginary parts. No bound on the length required to find one is asserted.

\subsection{Preprocessing, postprocessing and the transition}

More generally, a bound $\Phi(Z)\Phi(Z)^\dagger\le c\Phi(ZZ^\dagger+Z^\dagger Z)$ for all $Z$ and $c\ge0$ survives arbitrary channel encoding and decoding. For the encoding adjoint use the unital Schwarz inequality $\Psi(B)\Psi(B)^\dagger\le\Psi(BB^\dagger)$ with $B=\Phi(Z)$, then apply the bound. For the decoding adjoint substitute $Z=\Psi(A)$ in the bound, then apply Schwarz in both orders on its right side.

Positive capacity allows transmission of a single qubit with error tending to zero. For example, in an entanglement transmission code for several qubits, prepare all but one maximally mixed and discard their decoded outputs. The single-pair marginal tends to a Bell pair, hence the encoded and decoded qubit channel tends to the identity by finite-dimensional Choi continuity. The identity violates (1) for $Z=|0\rangle\langle1|$ on $|0\rangle$. Thus some finite block violates (1).

Choose a unit vector $u$ witnessing that violation. Subtract $\langle u,\Phi(Z)u\rangle I$ from $Z$. The difference of the two sides is unchanged because $\Phi$ is unital. Now $\Phi(Z)^\dagger u$ is nonzero and orthogonal to $u$. Normalize it to obtain $v$. With $\rho,C$ as in (2), set
\[
g=\operatorname{Tr}(ZC)=\|\Phi(Z)^\dagger u\|,\qquad
 a=\operatorname{Tr}(\rho ZZ^\dagger),\qquad b=\operatorname{Tr}(\rho Z^\dagger Z).
\]
Then $2g^2>a+b$, and $a\ge g^2$ by Schwarz. In particular $d=a-b>0$ (in this section, $d$ denotes the variance difference $a-b$ rather than a Hilbert-space dimension).

Conversely, for any orthonormal pair, $|\operatorname{Tr}(ZC)|\le\|\Phi(Z)^\dagger u\|$. The supremum of $|\operatorname{Tr}(ZC)|^2/(a+b)$ over positive denominators equals (2) by weighted Cauchy--Schwarz. Take $Z_{ji}=\overline{C_{ij}}/(\lambda_i+\lambda_j)$ where the denominator is positive and zero elsewhere. If $C=0$ the ratio is zero. Complete positivity gives
\[
\begin{pmatrix}\rho&C^\dagger\\ C&\mathcal T(|v\rangle\langle v|)\end{pmatrix}\ge0,
\]
so $C$ annihilates the kernel of $\rho$ and the omitted terms have zero numerator. This proves the fixed-block equivalence. We next show how a strict violation gives a finite block of positive coherent information.

\subsection{Extracting one Gaussian mode}

Following the permutation-invariant coding line of Bhalerao--Leditzky~\cite{BL25} and Agarwal et al.~\cite{Aga26}, symmetric Dicke-to-Fock cutoff convergence to a one-mode Gaussian loss--amplifier channel was proved for the qubit depolarizing channel by Ahmed et al.~\cite[Theorems~5--6]{Ahm26} (yielding $(\tau,y)=(t,(1-t^2)/t)$ in the units below, matching our single-use depolarizing parameters $a=(1+t)/2, b=(1-t)/2, g=t$), and a single-qubit fixed-pole transfer was given by Yu~\cite[Lemma~2]{Yu26a}. Here we extract a phase-insensitive Gaussian mode from an \emph{arbitrary} finite-dimensional channel block transition using two-copy phase cancellation, symmetric Dicke encoding, a trace-preserving Weyl-inversion receiver, and the Gaussian input lemma of Yu~\cite{Yu26a} (proved separately in Section 3). The point requiring care for a general channel is the receiver: the observable $Z$ can have nonzero second moment $\operatorname{Tr}(\rho Z^2)$, and convergence of moments by itself gives no physical decoding channel.

On two independent blocks define
\[
U=u\otimes u,\quad V=(v\otimes u+\mathrm i u\otimes v)/\sqrt2,\quad
 A=(Z\otimes I-\mathrm i I\otimes Z)/\sqrt{2d}.
\]
With $\sigma=\rho^{\otimes2}$ and $C'=\mathcal T^{\otimes2}(|V\rangle\langle U|)$, expansion gives
\[
\langle A\rangle_\sigma=\langle A^2\rangle_\sigma=0,\quad
 \langle AA^\dagger\rangle_\sigma=a/d,\quad
 \langle A^\dagger A\rangle_\sigma=b/d,\quad
 \operatorname{Tr}(AC')=g/\sqrt d,\quad
 \operatorname{Tr}(AC'^\dagger)=0.
\]
Indeed, the products of means vanish by centering, and the undesired conjugate transition and second moment cancel by $(-\mathrm i)^2=-1$. For $X=A+A^\dagger$, $Y=(A-A^\dagger)/\mathrm i$ the ordered second-moment matrix is $w I+\mathrm i\Omega$, with $\Omega_{12}=1=-\Omega_{21}$ and zero diagonal. Put
\[
w=(a+b)/d,\qquad \tau=g^2/d,\qquad y=w-\tau .
\]
Then $y-(1-\tau)=2b/d$, $y-(\tau-1)=2(a-g^2)/d$ and $\tau-y=(2g^2-a-b)/d$. Thus $|1-\tau|\le y<\tau$. In units $[Q,P]=2\mathrm i I$ the one-mode channel $\mathcal G$ with characteristic function $\chi_{\mathcal G(\eta)}(z)=\chi_\eta(\sqrt\tau\,z)\exp(-y|z|^2/2)$ satisfies the Gaussian input lemma.

For $M$ pairs encode the number states $|k\rangle$, $0\le k\le M$, isometrically as the normalized symmetric words with $k$ letters $V$ and $M-k$ letters $U$. Complete this to a channel by measuring the cutoff and replacing overflow by $U^{\otimes M}$. Using the oscillator annihilator $a=(Q+\mathrm i P)/2$ (so $[a,a^\dagger]=I$) and coherent states $|\xi\rangle=e^{-|\xi|^2/2}\sum_{k\ge0}(\xi^k/\sqrt{k!})|k\rangle$, for each fixed $|\xi\rangle$, the encoded density matrix approaches in trace norm the projector onto
\[
\left((U+\xi V/\sqrt M)/\sqrt{1+|\xi|^2/M}\right)^{\otimes M}.
\]
For each fixed $k$ the coefficient converges to $e^{-|\xi|^2/2}\xi^k/\sqrt{k!}$ by the binomial formula. Both number distributions have mean at most $|\xi|^2$, giving a uniform tail bound and hence norm convergence of the vectors after truncation.

For real two-vectors $z$ write $W_M(z)=[\exp(\mathrm i(z_1X+z_2Y)/\sqrt M)]^{\otimes M}$. On one pair of the product approximation the output means are $m_\xi/\sqrt M+O(M^{-1})$, with $m_\xi=2\sqrt\tau(\Re\xi,\Im\xi)$, and the ordered second moments differ from the above ones by $O(M^{-1/2})$. For any fixed ordered list $z_1,\ldots,z_h$ and $s=\sum_j z_j$, expansion on one pair therefore gives
\[
1+\frac{\mathrm i s\cdot m_\xi-w|s|^2/2
       -\mathrm i\sum_{j<k}z_j^{T}\Omega z_k}{M}
       +O(M^{-3/2}).
\]
The remainder estimate follows from the boundedness of $X,Y$ for the fixed inner block. Taking the $M$th power yields the exponential of the numerator as the limit of the expectation of $\prod_j W_M(z_j)$. The trace-norm approximation costs $o(1)$ because the product is unitary. By the Weyl relations this is precisely the ordered expectation of $\prod_j W(z_j)$ on $\mathcal G(|\xi\rangle\langle\xi|)$, where $W(z)=\exp(\mathrm i(z_1Q+z_2P))$.

\subsection{A trace-preserving receiver}

Fix a nonnegative integer $K$. For $0\le j\le K$ write $B_j=|0\rangle\langle j|$ in the oscillator number basis. Weyl inversion in the above units gives
\[
B_j=\int_{\mathbb R^2} h_j(z) W(z)\,d^2z,\qquad
 h_j(z)=\pi^{-1}\operatorname{Tr}(B_j W(-z)).
\]
Indeed $W(z)f(x)=e^{\mathrm i z_1(x+z_2)}f(x+2z_2)$, so ordinary Fourier inversion in $z_1$ recovers the integral kernel, with the factor two from the translation. These kernels $h_j$ are Schwartz functions since the number wave functions are Hermite functions. The integrals can be taken weakly.

Replace $W$ by $W_M$ in each integral to get $B_{j,M}$, of norm at most $\|h_j\|_1$. Ordered moments of these operators and their adjoints converge on each encoded coherent input by dominated convergence, since adjoints just negate Weyl arguments. Set
\[
S_M=\sum_{j=0}^K B_{j,M}^\dagger B_{j,M},\qquad
 f(r)=1/\sqrt{\max(1,r)},\qquad
 D_{j,M}=B_{j,M} f(S_M).
\]
The operator $L_M=\sum_{j=0}^K |j\rangle\otimes D_{j,M}$ is a contraction since $L_M^\dagger L_M=\min(S_M,I)$ by functional calculus. The decoder on $\omega$ outputs the partial trace over the second factor of $L_M\omega L_M^\dagger$, with $\operatorname{Tr}[(I-L_M^\dagger L_M)\omega]$ on a separate orthogonal flag. This is completely positive and trace preserving for every $M$.

The spectra of $S_M$ lie in $[0,\sum_{j=0}^K\|h_j\|_1^2]$. Uniform polynomial approximation of $f$ there extends moment convergence to the expectations of $D_{j,M}^\dagger D_{i,M}$, which are the $ij$ entries of the decoded state. In the limit $S=\sum_j B_j^\dagger B_j$ is the projection onto the first $K+1$ levels, $f(S)=I$ and $B_j^\dagger B_i=|j\rangle\langle i|$. Thus the limiting channel on coherent projectors is $\mathcal G$ followed by projection onto these levels with a trace-preserving overflow flag. The output dimension is now fixed, so entrywise convergence implies trace-norm convergence.

The complex span of coherent projectors is trace-norm dense in trace class. A bounded operator annihilating it under the trace pairing has identically zero coherent diagonal. Multiplying by $e^{|\xi|^2}$ and taking derivatives in $\xi,\bar\xi$ at zero recovers every matrix entry from an absolutely locally convergent series. Trace-norm contractivity of the channels therefore extends convergence to all trace-class inputs, and then to inputs with a fixed finite reference by taking its matrix entries.

Choose the rank-two positive input from the Gaussian input lemma with a two-dimensional purifying reference $F$. Coherent information is $-S(F\mid B)$ for receiver $B$. First choose $K$ large enough to keep it strictly positive. Indeed the flagged cutoff, embedded back into the oscillator plus a flag, converges in trace norm on the fixed state, and conditional entropy continuity with finite $F$~\cite{Win16} is independent of the receiver dimension. Next project the purified input onto a large fixed input cutoff and normalize, preserving positivity by the same continuity. Finally choose $M$ larger than that input cutoff and sufficiently large for the decoded output to retain positive coherent information. On this selected input the finite encoder is an isometry. Data processing gives positive coherent information before decoding as well. The quantum coding theorem~\cite{Dev05} applied to that finite block of $2Mn$ uses proves $Q(\mathcal N)>0$.

\subsection{A trichotomy}

Let $R_\infty$ be the supremum of (2) over block lengths and orthonormal pairs, with the empty supremum set to zero. It equals zero on replacement channels, $1/2$ on all other zero-capacity channels, and one on positive-capacity channels.

Indeed Schwarz gives $R\le1$. A replacement channel kills every transition. For any other channel some adjoint Hermitian observable is nonscalar. Two of its orthogonal eigenvectors give output states distinguishable by repeated independent measurement and a threshold decision with both errors tending to zero. Use the normalized sum and difference of the two repeated input words as $u,v$ and the signed binary decision as a Hermitian contraction $Z$. The two off-diagonal cross terms $\operatorname{Tr}(Z\mathcal T(|c_0\rangle\langle c_1|))$ and $-\operatorname{Tr}(Z\mathcal T(|c_1\rangle\langle c_0|))$ are negatives of one another's complex conjugates since $Z$ is Hermitian, so their real parts cancel identically; hence the real part of $\operatorname{Tr}(ZC)$ is half the difference of the two biases and tends to one, while $a+b\le2$. Hence $R_\infty\ge1/2$. The sufficiency proof using the Gaussian input lemma gives equality at zero capacity.

Finally, if $c=\max(1/2,R_\infty)$, then every block satisfies $\Phi(Z)\Phi(Z)^\dagger\le c\Phi(ZZ^\dagger+Z^\dagger Z)$. To see this on $u$, center $Z$ as above. The centered inequality follows by taking $v$ parallel to the centered $\Phi(Z)^\dagger u$ when nonzero. Restoring the mean adds its squared modulus on the left and $2c$ times that amount on the right. By preprocessing and postprocessing the bound passes to every coded channel. At positive capacity a sequence tends to the qubit identity, forcing $c\ge1$ by the same rank-one test as before.

\section{A one-mode input with positive coherent information}\label{sec:3}

We give a self-contained proof of the Gaussian input lemma supplying the oscillator input for the channel criterion (the depolarizing-specific symmetric transfer goes back to Ahmed et al.~\cite[Theorems~5--6]{Ahm26}, and Yu~\cite[Lemma~2]{Yu26a} gives a separate qubit-channel transfer; our general finite-dimensional extraction and receiver are proved in Section 2). The reflected signals, squeezed probe and joint density argument are due to Yu~\cite[Section~2, Lemma~1]{Yu26a}. We follow that construction and bound the receiver's uncertainty by the log loss of an explicit predictor. See also Yu's companion work on generalized amplitude damping~\cite{Yu26b}. Only the phase-insensitive form of the lemma is needed here.

On $L^2(\mathbb R)$ take $Q=x$, $P=-2\mathrm i\,d/dx$, so $[Q,P]=2\mathrm i I$ and the vacuum covariance is $I$. Write
\[
W(k)=\exp(\mathrm i(k_1Q+k_2P)),\qquad
 \chi_A(k)=\operatorname{Tr}(A W(k)).
\]
For $\tau>0$ and $y\ge|1-\tau|$ let $\mathcal G$ be the channel specified by
\[
\chi_{\mathcal G(A)}(k)=\chi_A(\sqrt\tau\, k)\exp(-y|k|^2/2).
\]
For example, set $b=\sqrt{|1-\tau|}$ and $\sigma=\operatorname{sign}(1-\tau)$. On the input and an independent vacuum mode make the linear change of positions by
\[
M=\begin{pmatrix}\sqrt\tau & b\\ -\sigma b & \sqrt\tau\end{pmatrix}
\]
and of momenta by $M^{-T}$. The determinant is one, so the unitary $\psi(x)\mapsto\psi(M^{-1}x)$ on the two position coordinates implements the change. The first output quadratures are $\sqrt\tau\,Q_1+bQ_2$ and $\sqrt\tau\,P_1+\sigma bP_2$. Keep that output and add an independent classical Gaussian displacement of covariance $(y-b^2)I$. The vacuum characteristic function $\exp(-|k|^2/2)$ gives the stated action, also when $b=0$.

\textbf{Gaussian input lemma (Yu).} If $|1-\tau|\le y<\tau$, there is a rank-two state of finite mean oscillator number with strictly positive coherent information through $\mathcal G$.

\textbf{Proof.} Entropies here use natural logarithms. If $y=0$, then $\tau=1$ and the channel is the identity. The equal mixture of the first two number states suffices. Henceforth $y>0$.

\subsection{Reflected signals}

Take a nonzero real $f\in C_c^\infty(0,\infty)$ extended by zero. Put $f_+(x)=f(x)$, $f_-(x)=f(-x)$ and $Z=\int_0^\infty f(x)^2\,dx$. The two normalized vectors $f_\pm/\sqrt Z$ have disjoint supports and finite expectation of $(Q^2+P^2-2I)/4$. Let $L$ be their equiprobable classical label and $\rho$ the average input state.

Write $B,E$ for the receiver and environment of an isometric dilation. The receiver states have finite mean oscillator number by the channel action, hence finite entropy by comparison with a Gibbs state. For either pure signal, the receiver and environment have the same nonzero eigenvalues. The environment mixture has finite entropy as well, since mixing two states adds at most $\log 2$ to the mean entropy. Cancelling the two mean entropies gives
\[
I_c(\rho,\mathcal G)=S(B)-S(E)=H(L\mid E)-H(L\mid B).
\]
We will make the receiver term small compared with the environment term. The estimates below multiply both by the same $Z$.

Define $u=y/\tau$. Choose $V>\max\{1,y/(\tau^2-y^2)\}$ and set
\[
\alpha=\frac{y+1/V}{4\tau},\qquad
 \lambda=\alpha-\frac{\tau}{4(V+y)} .
\]
Then $\lambda>0$, because
\[
(y+1/V)(V+y)=(1+y)^2+y(V-1)^2/V>\tau^2.
\]
Also $y^2+y/V<\tau^2$, so we may choose
\[
2\alpha<D<1/(2u).
\]
Fix all these parameters independently of $f$.

\subsection{Receiver estimate}

Measure the output position and divide by $\sqrt\tau$. The conditional distribution of this measurement is that of the input position plus independent centered Gaussian noise of variance $u$, by setting $k_2=0$ in the channel formula. Denote the measured value by $q$. Put $a=D/(1-2uD)$ and predict the positive label with probability
\[
\widehat p_+(q)=\frac1{1+\exp(-a q|q|)},\qquad
 \widehat p_-(q)=1-\widehat p_+(q).
\]
The expected log loss $\mathbb E[-\log\widehat p_L(q)]$ dominates $H(L\mid q)$ by nonnegativity of the relative entropy of the posterior with respect to the predictor. Data processing gives $H(L\mid B)\le H(L\mid q)$. For the continuous measurement one may first take finite interval partitions with mesh tending to zero on expanding compact sets and two tail bins. The posterior converges pointwise because the two densities are continuous and positive, and the binary entropy is bounded.

Given the positive label and input position $x>0$, $q$ is normal with mean $x$ and variance $u$. On both half-lines,
\[
-\log\widehat p_+(q)\le e^{-a q^2}+(1+a q^2)\mathbf1_{\{q<0\}}.
\]
The first term has conditional expectation $(1+2ua)^{-1/2}e^{-Dx^2}$ by completing the square, using $a/(1+2ua)=D$. The second has conditional expectation at most $(1+au)e^{-x^2/(2u)}/2$, since $(q-x)^2\ge q^2+x^2$ on the negative ray. Now $(1+2ua)^{-1/2}\le1$ and $D<1/(2u)$. Integrating over $x$ and using reflection for the other label gives
\[
ZH(L\mid B)\le \left(1+\frac{1+au}{2}\right)R_f,
 \qquad R_f=\int_0^\infty e^{-Dx^2}f(x)^2\,dx .
\]

\subsection{Environment estimate}

For a separate bound on the same unmeasured state, project the receiver onto the normalized squeezed vector
\[
\psi_V(x)=(2\pi V)^{-1/4}\exp(-x^2/(4V)).
\]
Let $K=\mathcal G^*(|\psi_V\rangle\langle\psi_V|)$. We record the normalization explicitly. In the position representation
\[
(W(k)g)(x)=e^{\mathrm i k_1(x+k_2)}g(x+2k_2),\qquad
 \chi_A(k)=\int_{\mathbb R}e^{\mathrm i k_1 x}A(x+k_2,x-k_2)\,dx .
\]
Fourier inversion in $x$ and the absolute Jacobian two of $(x,k_2)\mapsto(x+k_2,x-k_2)$ give
\[
\operatorname{Tr}(AB)=\frac1\pi\int_{\mathbb R^2}\chi_A(k)\chi_B(-k)\,d^2 k
\]
first for Schwartz kernels and then in the Hilbert--Schmidt pairing by density. The squeezed projector has characteristic function $\exp[-(V k_1^2+V^{-1}k_2^2)/2]$. In the trace pairing with $\mathcal G(A)$, changing variables to $\sqrt\tau\,k$ leaves the Gaussian
\[
\tau^{-1}\exp\left[-\frac{(V+y)k_1^2+(1/V+y)k_2^2}{2\tau}\right]
\]
paired with $\chi_A$. Inverting at midpoint $(x+x')/2$ and half-difference $(x-x')/2$ yields
\begin{equation*}
\begin{aligned}
 K(x,x')&=c\exp\left[-\frac{\tau(x+x')^2}{8(V+y)}
                   -\frac{(1/V+y)(x-x')^2}{8\tau}\right]\\
 &=c\exp\left[-\alpha(x^2+x'^2)+\lambda(x+x')^2/2\right],
 \qquad c=\frac1{\sqrt{2\pi\tau(V+y)}} .
 \end{aligned}
\end{equation*}
The inverse Gaussian is a Hilbert--Schmidt kernel. Testing against rank-one operators formed from Schwartz vectors identifies it with the bounded adjoint image.

Let $\gamma$ be the standard Gaussian probability on the line, $Jg(z)=g(-z)$, and define
\[
Tf(z)=\int_0^\infty f(x)e^{-\alpha x^2+\sqrt\lambda zx}\,dx .
\]
In the successful projection branch the unnormalized environment vectors for the two normalized inputs have Gram entries $\langle f_i,K f_j\rangle/Z$. The Gaussian moment generating function represents $\exp(\lambda(x+x')^2/2)$ as the integral of $\exp(\sqrt\lambda z(x+x'))$ against $\gamma$. Thus the Gram matrix is $c/Z$ times that of $Tf,JTf$ in $L^2(\gamma)$. Compact support and the Gaussian tail justify the interchange. In particular the success probabilities for the two labels agree, since $J$ preserves the norm. This is also the parity symmetry of the channel and the even probe.

Reveal to the environment a flag $F$ recording success or failure of the measurement on \textbf{the receiver}. Forgetting the flag leaves $LE$ unchanged, so strong subadditivity gives $H(L\mid E)\ge H(L\mid EF)$. The latter is the weighted average of the two branch entropies. They are finite on branches of positive probability by concavity of entropy and finiteness of the original environment entropy. The failure term is nonnegative because the label is classical. The success probability is $c\|Tf\|_2^2/Z$. Conditional on success the two equiprobable pure environment states have overlap magnitude
\[
r_f=\frac{|\langle Tf,JTf\rangle|}{\|Tf\|_2^2}
\]
when $Tf\ne0$. The nonzero spectrum of their equal mixture is obtained from the normalized two-by-two Gram matrix, with eigenvalues $(1\pm r_f)/2$ after including possible zeros. Writing $h$ for binary entropy, we obtain
\[
ZH(L\mid E)\ge c\|Tf\|_2^2\left[\log2-h((1+r_f)/2)\right].
\]

\subsection{Simultaneous approximation}

It remains to make $R_f$ small while $Tf$ approaches the constant one. We prove that
\[
\{(e^{-Dx^2/2}f,Tf): f\in C_c^\infty(0,\infty;\mathbb R)\}
\]
is dense in the real Hilbert space $L^2(0,\infty)\oplus L^2(\gamma)$. Suppose $(v,g)$ is orthogonal to this linear space. The function
\[
F_0(w)=\int g(z)e^{\sqrt\lambda zw}\,d\gamma(z)
\]
is entire by local domination of every derivative using the Gaussian tail. Cauchy--Schwarz gives $|F_0(w)|\le\|g\|_2 e^{\lambda(\Re w)^2}$. Testing against compactly supported $f$ and interchanging the integrals gives $F_0(x)=-e^{-\delta x^2}v(x)$ almost everywhere on $(0,\infty)$, where $\delta=D/2-\alpha>0$.

Consequently $I_0=\int_0^\infty F_0(x)\,dx$ converges absolutely. In the closed right half-plane put
\[
A(w)=\frac{I_0-\int_0^w F_0(z)\,dz}{1+w}.
\]
On the real ray the numerator is the tail integral. Using Cauchy--Schwarz and $(x+t)^2\ge x^2+t^2$ for $x,t\ge0$ gives $|A(x)|\le C e^{-\delta x^2}$. On the half-plane, integrate along the straight segment and use $|1+w|\ge\max(1,|w|)$ to get $|A(w)|\le C e^{\lambda(\Re w)^2}$. The constant $C$ is independent of the sector angle used next.

Fix $0<\beta<\pi/2$ and set
\[
b_\beta=\frac{\lambda\cos^2\beta+\delta\cos(2\beta)}{\sin(2\beta)} .
\]
The function $A(w)e^{(\delta+\mathrm i b_\beta)w^2}$ is bounded by $C$ on the rays of arguments $0$ and $\beta$. On the second ray the added real exponent is $-\lambda |w|^2\cos^2\beta$. Inside, the growth is at most $C e^{C_\beta |w|^2}$. Choose $2<\kappa<\pi/\beta$ and multiply by
\[
\exp[-\varepsilon(e^{-\mathrm i\beta/2}w)^\kappa],\qquad\varepsilon>0,
\]
taking the rotated argument between $-\beta/2$ and $\beta/2$. The real part of the rotated power is at least $|w|^\kappa\cos(\kappa\beta/2)>0$ away from zero. The maximum principle on sufficiently large truncated sectors, followed by $\varepsilon\downarrow0$ at fixed $w$, gives
\[
|A(r e^{\mathrm i\theta})|\le C\exp\{r^2[-\delta\cos(2\theta)+b_\beta\sin(2\theta)]\},
 \qquad 0<\theta<\beta .
\]
Now fix $r>0$ and $0<\theta<\pi/2$. As $\beta\uparrow\pi/2$, $b_\beta\to-\infty$ while $C$ stays fixed. Thus $A$ vanishes on the open quadrant. Differentiating its numerator and using the identity theorem gives $F_0\equiv0$. On the imaginary axis this is the Fourier transform of $g\,d\gamma$ at all real frequencies since $\lambda>0$. Uniqueness gives $g=0$, and then $v=0$, proving density.

Choose a sequence of such pairs tending to $(0,1)$. Then $R_f\to0$, $\|Tf\|_2^2\to1$ and $r_f\to1$. The receiver upper bound tends to zero and the environment lower bound tends to $c\log2>0$, both with the same factor $Z$ on the left. Fix a member with strictly positive difference \textbf{before} dividing by its finite $Z>0$. This proves the lemma. The wave functions may change sign, and no uniform bound on their energies along the approximating sequence is asserted. $\square$

\section{One-way distillation at every strict CHSH violation}\label{sec:4}

For a finite-dimensional bipartite state $\omega$ let $S(\omega)$ be the maximum expectation of
\[
(A_0+A_1)\otimes B_0+(A_0-A_1)\otimes B_1
\]
over Hermitian contractions on the two sides. These are the signed observables of binary measurements. Let $D_{\to}$ and $D_{\leftarrow}$ denote asymptotic singlet rates per input copy under local quantum operations and classical communication in the indicated direction.

\textbf{Theorem.} For every $0<\delta\le2\sqrt2-2$ there exists $f(\delta)>0$, independent of both local dimensions, such that
\[
S(\omega)\ge2+\delta\quad\Longrightarrow\quad
 \min\{D_{\to}(\omega),D_{\leftarrow}(\omega)\}\ge f(\delta).
\]
The two protocols may differ. They act on independent copies of the underlying quantum systems and may depend on $\omega$. The compactness argument alone gives no practical rate estimate. It gives no security guarantee for a protocol using only measured classical outcomes, a distinction relevant to Farkas et al.~\cite{Far21}.

\subsection{Channels and binary measurements}

Suppose applying a channel $\mathcal T$ to one side of some state permits a score above two. The input may be mixed and its reference marginal arbitrary. Pull the receiver observables back by $\Phi=\mathcal T^*$. On the reference one may take both observables to be reflections by maximizing the real linear functional in each separately. Jordan's lemma splits the two reflections into common invariant blocks of dimension at most two. A one-dimensional block cannot exceed two. On an irreducible two-dimensional block their half-sum and half-difference are $\alpha X,\beta Y$ for orthogonal Pauli axes, with $\alpha^2+\beta^2=1$. This follows from anticommutation of the half-sum and half-difference and the unit lengths of the two Pauli vectors.

The expectation on the full state is bounded by the largest block norm. On a two-dimensional block half the pulled-back operator has zero diagonal blocks and conjugate off-diagonal blocks, so its norm is
\[
\|\alpha\Phi(B_0)+\mathrm i\beta\Phi(B_1)\|.
\]
Some such norm exceeds one. Taking $Z=\alpha B_0+\mathrm i\beta B_1$ gives
$(ZZ^\dagger+Z^\dagger Z)/2=\alpha^2B_0^2+\beta^2B_1^2\le I$.
As $\Phi$ is positive and unital, (1) fails. The quadratic criterion implies $Q(\mathcal T)>0$.

Conversely, a code transmitting a qubit with sufficiently high fidelity preserves a CHSH violation on half a Bell pair. Absorb the encoder in the joint input and pull the binary measurements back through the decoder. Thus $Q(\mathcal N)=0$ exactly when every power of $\mathcal N$ applied to one side forbids a CHSH violation for every input. By Wolf, P\'erez-Garc\'ia, and Fern\'andez~\cite[Proposition~2]{WPF09}, a pair of binary measurements is incompatible exactly when it enables a CHSH violation with a suitable state and measurements on the other side. Equivalently, at zero capacity every tensor power of the adjoint makes every pair of binary measurements jointly measurable. This is the binary-pair version of incompatibility breaking~\cite{Hei15}.

\subsection{From a channel code to one-way distillation}

Restrict Alice to the support of $\omega_A$, of rank $r$, and diagonalize it there with eigenvalues $\lambda_j>0$. The filter $\sqrt{\lambda_{\min}}\,\omega_A^{-1/2}$ succeeds with probability $r\lambda_{\min}>0$. Its normalized success state $J$ has first marginal $I/r$, hence is the normalized Choi state of a channel $\mathcal T$ with input dimension $r$. In the chosen basis,
\[
J=(\mathrm{id}\otimes\mathcal T)(|\Omega_r\rangle\langle\Omega_r|),\qquad
 \omega=(\mathrm{id}\otimes\mathcal T)(|\psi\rangle\langle\psi|),
 \quad |\Omega_r\rangle=r^{-1/2}\sum_j |jj\rangle,\quad
 |\psi\rangle=\sum_j\sqrt{\lambda_j}|jj\rangle .
\]
Apply the channel argument to the violation on $\omega$ itself. No violation on $J$ is assumed.

If $Q(\mathcal T)>0$, choose a fixed finite code of length $m$ transmitting half a Bell pair with fidelity at least $0.99$, using fidelity to a pure target to mean its overlap. Put $d=r^m$. Let $\sigma$ be the joint state of the reference qubit and the $d$-dimensional channel input after encoding. On the first half of $|\Omega_d\rangle$ Alice can prepare $\sigma$ with probability $1/d$ by the trace-nonincreasing completely positive map $\mathcal F$ specified by
\[
\mathcal F(|i\rangle\langle j|)
 = (I\otimes\langle i|)\sigma(I\otimes|j\rangle).
\]
Indeed its unnormalized Choi matrix in output-input order is $\sigma$, and the input marginal of $\sigma$ is bounded by $I$. Consequently $(\mathcal F\otimes\mathrm{id})(|\Omega_d\rangle\langle\Omega_d|)=\sigma/d$. This map commutes with the remote channel. Applied to $J^{\otimes m}$ it gives exactly the coded simulation on success. Alice alone reports successful positions. Bob decodes without sending any message.

Repeat the fixed filters and code on independent blocks. The success probability per group of $m$ original copies is $(r\lambda_{\min})^m/d>0$ even if one requires all $m$ filters in the group to succeed. Retain a fixed fraction below that probability, counting a shortage as failure of vanishing probability. An isotropic twirl using forward shared randomness followed by one-way hashing~\cite{DW05} yields positive rate on the retained pairs. Interchanging the parties proves positivity in the reverse direction.

More generally, $D_{\to}(\omega)>0$ holds exactly when some finite number of copies admits a trace-nonincreasing completely positive operation on Alice alone whose conditional state, on a branch of positive probability, violates CHSH. Sufficiency follows by repeating this filter and applying the preceding argument. For necessity take a one-way protocol producing a pair close enough to a Bell pair to violate CHSH on average. Defer all of Bob's operations to the end since his outcomes never affect Alice. This gives an instrument on Alice and a channel on Bob conditional on her transcript. Some transcript gives a score above two, with Bob's channel absorbed into his two observables. Finite instruments suffice at a strict margin. Equivalently one can group transcripts with close pulled-back observable pairs using a finite norm net, incurring arbitrarily small score loss. This uses only a sender-side filter, in contrast with the general preprocessing of Masanes~\cite{Mas06}. Commuting this filter through the Choi representation above also proves the reverse implication $D_{\to}(\omega)>0\Rightarrow Q(\mathcal T)>0$ by the channel argument on a tensor power.

\subsection{A bound depending only on the violation}

Choose maximizing reflections on both sides. Alice measures her Jordan block and announces it. The average conditional score is unchanged, so the fraction with score at least $2+\delta/2$ is at least
\[
p_\delta=\frac{\delta/2}{2\sqrt2-2-\delta/2}
\]
by the quantum maximum $2\sqrt2$. Each such Alice block has dimension two. Bob resolves his own Jordan blocks locally, without reporting the result. On a two-dimensional block rotate his reflections into the form $Z,\cos\theta\,Z+\sin\theta\,X$ with $\theta\in[0,\pi]$, where $X,Z$ are Pauli matrices. A one-dimensional block embeds in the appropriate eigenspace at $\theta=0$ or $\pi$. Keep the rotated qubit and a classical label for a representative angle within $\delta/8$. This is a deterministic local channel. The second observable changes in norm by at most $\delta/8$ and its coefficient has norm at most two. Thus the new state still achieves $2+\delta/4$ on dimensions at most $2$ and $2(1+\lceil 8\pi/\delta\rceil)$.

Pad to these fixed dimensions. The set of states with score at least $2+\delta/4$ is compact by continuity. Every point admits a fixed finite deterministic (CPTP) one-way LOCC protocol delivering one pair of fidelity at least $0.99$, supplied directly by the definition of $D_{\to}(\omega)>0$ (rather than the post-selected filter above). On an open neighborhood the same protocol gives fidelity at least $0.98$. A finite subcover has a largest input length $m_\delta<\infty$. The twirled hashing yield per such output pair is at least
$c_0=1-h_2(0.02)-0.02\log_2 3>0$, with $h_2$ binary entropy in bits. For each fixed initial state there are finitely many Alice classes, so they can be grouped separately with asymptotically negligible rounding loss. Taking slack for empirical frequencies yields $f(\delta)=p_\delta c_0/(2m_\delta)$ for $D_{\to}$; interchanging the roles of Alice and Bob (so Bob measures and announces his Jordan block) yields the same bound for $D_{\leftarrow}$. A product state can reach two, showing sharpness of the threshold for a universal guarantee.

\subsection{An effective dimension-free rate for a specified violation}

For a positive rational gap $\delta\le2\sqrt2-2$ a strictly positive rate guarantee can even be computed in principle. There is no claim of practical efficiency. The same construction gives a dimension-free rate for a \textbf{channel} permitting a score of at least $2+\delta$ on one use, without free classical communication.

Let $d=2(1+\lceil32/\delta\rceil)$ (using $32>8\pi$ to keep the ceiling rational in $\delta$). Consider all channels from a qubit to dimension $d$ for which some joint input with a qubit reference gives a score at least $2+\delta/4$. This is a compact set by the Choi representation and compactness of states and observables. Each channel has positive capacity by the preceding result. Consequently for some common length $N_{\mathrm{blk}}$ every one of these channels admits an unassisted qubit code with entanglement fidelity at least $0.98$. Indeed at each point take a code of fidelity above $0.99$, use continuity, take a finite subcover and pad shorter codes with unused inputs.

Find such an $N_{\mathrm{blk}}$ by testing successive integers. For fixed $N_{\mathrm{blk}}$ the assertion is a sentence of the first-order theory of the reals. Quantify over the channel's Choi matrix, the input state and four contractions witnessing the score, and then over Choi matrices of the encoder and decoder. The universal assertion is that whenever the score and channel conditions hold, such an encoder and decoder exist. Positivity, normalization, trace preservation and the score and fidelity comparisons are polynomial conditions with rational coefficients after splitting complex entries. The Bell projector has rational entries and the tensor power has fixed degree. Real quantifier elimination~\cite{Bas14} decides each test, and the compactness argument proves termination.

Any finite-dimensional channel permitting $2+\delta$ reduces to this compact set by ordinary encoding and decoding. First choose a two-dimensional reference block with score at least $2+\delta$ as in the channel argument above, then a pure joint input attaining at least that score by linearity. Its Schmidt rank is two, hence the input support is reached by a qubit isometry. The receiver's block and angle compression above loses at most $\delta/4$ and fits in dimension $d$. Apply the length-$N_{\mathrm{blk}}$ code. Its qubit channel has coherent information on the maximally mixed input at least $c_0$. Indeed twirling the joint reference-output state about the target Bell vector preserves its overlap and cannot increase coherent information by concavity of conditional entropy and local unitary invariance. The resulting isotropic state gives the stated bound. Coding for the effective channel yields $Q(\mathcal{N})\ge c_0/N_{\mathrm{blk}}$ per original use.

For the state result, each retained Alice block after Bob's compression has score at least $2+\delta/4$. Its qubit marginal has smaller eigenvalue $\lambda_{\min}\ge\delta^2/512$. In fact projecting a purification onto the leading Alice eigenvector and normalizing changes the state by $2\sqrt{\lambda_{\min}}$ in trace norm $\|\cdot\|_1$ before tracing out the purifying system. The projected state is product and the CHSH operator has norm at most $2\sqrt2$, so $\delta/4\le4\sqrt{2\lambda_{\min}}$. The corresponding Choi channel therefore belongs to the compact family, and the length-$N_{\mathrm{blk}}$ preparation above succeeds with probability $\lambda_{\min}^{N_{\mathrm{blk}}}$. Repetition, forward communication and hashing give the computable lower bound
\[
\min(D_{\to},D_{\leftarrow})\ \ge\
 \frac{p_\delta c_0}{2N_{\mathrm{blk}}}\left(\frac{\delta^2}{512}\right)^{N_{\mathrm{blk}}} .
\]
Here $N_{\mathrm{blk}}$ depends only on the supplied violation gap. This search gives no test for deciding vanishing capacity on arbitrary channels.

\section{A one-pair test for superactivation}\label{sec:5}

Two familiar classes obey (1) on every power by direct inequalities. An antidegradable channel has an extension with two receivers of the same marginal. Write $Z=X+\mathrm iY$ with $X,Y$ Hermitian. Apply unital Schwarz for the extension adjoint to $X\otimes I+\mathrm i I\otimes Y$. Its product with its adjoint is $X^2\otimes I+I\otimes Y^2$ because the factors commute. This gives (1). For a channel whose Choi matrix is positive under partial transpose (PPT), the ordinary adjoint and its composition with output transposition are both unital completely positive. Apply Schwarz to $Z$ for the former and $Z^T$ for the latter, then add. Both constructions pass to tensor powers within their respective class.

A product of channels from different classes can violate the inequality on just one pair. We use the superactivation mechanism of Smith and Yard~\cite{SY08} and a signed swap of the type in Badzi\k{a}g et al.~\cite[Appendix~A, (A3)--(A4)]{Bad14}, with a diagonal noise block.

Set $d=64$, $q=1/\sqrt d=1/8$ and $h_{ij}=(-1)^{i\cdot j}$ on six-bit indices. On two $d$-dimensional registers $A',B'$ define
\[
U_W=\sum_{ij}h_{ij}|ij\rangle\langle ji|,\quad
 D=\sum_i|ii\rangle\langle ii|,\quad
 G=I/d^2,\quad X=U_W/d^2,\quad Y=D/d^{3/2}.
\]
Use input reference $AA'$ and output $BB'$, where $A,B$ are key qubits. In order $00,01,10,11$ on $AB$ the normalized Choi state is
\[
J=\frac1{2(1+q)}
 \begin{pmatrix}
 G&0&0&X\\
 0&Y&0&0\\
 0&0&Y&0\\
 X^\dagger&0&0&G
 \end{pmatrix}.
\]
The signed permutation $U_W$ is unitary, giving positivity. The input marginal is $I/(2d)$ since $\operatorname{Tr}_{B'}(G+Y)=(1+q)I/d$. Transposing $BB'$ moves the off-diagonal blocks to the middle pair and turns $X$ into $\sum_{ij}h_{ij}|ii\rangle\langle jj|/d^2$. On the range of $D$ this is $d^{-3/2}$ times a unitary by Walsh orthogonality, and it vanishes on the complement. Thus $J$ defines a PPT channel.

Send the logical qubit into the key input. Entangle the shield input maximally with the input of a $d$-dimensional erasure channel of erasure probability $1/2$. The latter channel has a symmetric extension by routing its input to a uniformly random receiver and giving the other an erasure flag.

When the shield arrives, the logical Choi state is $J$ with $A'$ now at the receiver. Measure $\{I-D,D\}$ on $A'B'$. On $I-D$ apply $U_W$ controlled by key value one on $B$ and trace out both shields. Since $U_W$ preserves the subspaces and $XU_W^\dagger=G$, this leaves an identity channel of conditional weight $(1-1/d)/(1+q)=1-q$. On $D$ replace the output with a fixed flag of conditional weight $q$. If the shield was erased, dephase the output key and discard the remaining shield. The diagonal entries of $J$ give a binary symmetric channel with multiplier $z=(1-q)/(1+q)=7/9$ on the diagonal Bloch axis and zero on the other axes. Keep all branch flags, including the replacement outcome.

For $u=|+\rangle,v=|-\rangle$ the identity and replacement ratios are one and zero. The dephased branch has $\rho=I/2$ and $C=z\sigma_z/2$, hence ratio $z^2/2$. Each flag multiplies both matrices by its probability, so (2) adds the probability-weighted ratios. The deterministic coded channel gives
\[
R=(1-q)/2+z^2/4=7/16+49/324=763/1296>1/2 .
\]
By the preprocessing and postprocessing property, the product channel itself violates (1) on that single pair.

\section{Multi-copy qubit depolarizing channel: obstructions and exact three-use violations}\label{sec:6}

\noindent\emph{Notation for Sections~\ref{sec:6}--\ref{sec:7}.} Throughout these two sections, $p=(1+t)/2$ and $q=(1-t)/2$ denote the single-bit survival and flip probabilities of the qubit depolarizing channel $D_t(A)=tA+(1-t)\operatorname{Tr}(A)I/2$, whereas $p_{\mathrm{err}}=3(1-t)/4$ denotes the total Pauli error probability ($\mathcal{D}_{p_{\mathrm{err}}}=D_t$). In Section~\ref{sec:6} the symbol $W$ denotes the $8\times 8$ integer witness matrix (distinct from the Weyl operators $W(z)$ of Sections~\ref{sec:2}--\ref{sec:3} and the Walsh swap $U_W$ of Section~\ref{sec:5}).

\subsection{Three uses are necessary to improve the one-use ratio test}

For $D_t(A)=tA+(1-t)I\operatorname{Tr}(A)/2$ with $0<t<1$, the maximum of (2) over unit directions $v\perp u$ is $t^2$ at every fixed pure base $u$ for both one and two uses. The one-site result follows by covariance and evaluation on $|0\rangle,|1\rangle$. For two sites use local covariance to put $u=c|00\rangle+s|11\rangle$ with $c,s\ge0$ and $c^2+s^2=1$. Write $p=(1+t)/2$ and $q=(1-t)/2$ for a bit's survival and flip probabilities.

The three directions $|01\rangle,|10\rangle,s|00\rangle-c|11\rangle$ have mutually orthogonal transitions for the weighted inner product of (2). Indeed $\rho$ preserves parity and equals $pq I$ on the odd subspace. The last transition preserves parity. The first two switch it and use distinct odd indices on each side. For example the first transition is
\[
t\big[p|01\rangle(c\langle00|+s\langle11|)
     +q(s|00\rangle+c|11\rangle)\langle10|\big].
\]
The even block of $\rho$ plus $pq I$ is
\[
H=\begin{pmatrix}q+tc^2&t^2cs\\ t^2cs&q+ts^2\end{pmatrix}.
\]
For either odd direction $R/t^2$ therefore equals
\[
p^2(c,s)H^{-1}(c,s)^T+q^2(s,c)H^{-1}(s,c)^T=1.
\]
After multiplication by $\det H$ both sides are $pq+t^2(1-t^2)c^2s^2$.

For the even direction the odd block of the transition vanishes. On inputs supported on even parity, the even output has constant trace weight $w=(1+t^2)/2$. After division by $w$ its Bloch multipliers are $x=t^2/w,x,z=t/w$ in the basis $|00\rangle,|11\rangle$. For the normalized qubit channel put $c=\cos(\theta/2)$ and $s=\sin(\theta/2)$. The output Bloch vector is $r=(x\sin\theta,0,z\cos\theta)$. Two unit orthogonal tangents of the input sphere give output tangents, up to signs, $(x\cos\theta,0,-z\sin\theta)$ and $(0,x,0)$.

To evaluate (2), write the normalized transition as $C_0$ and use its two Hermitian parts $(C_0+C_0^\dagger)/2$ and $(C_0-C_0^\dagger)/(2\mathrm i)$ as density matrix derivatives. Their squared entries add to $(|(C_0)_{ij}|^2+|(C_0)_{ji}|^2)/2$. For a qubit derivative $B$ with Bloch tangent $\dot r$, diagonalizing the state gives
\[
\sum_{ij}\frac{2|B_{ij}|^2}{\lambda_i+\lambda_j}
 =|\dot r|^2+\frac{(r\cdot\dot r)^2}{1-|r|^2}.
\]
Thus the original ratio is $w$ times the mean of these two forms, namely
\begin{equation}
R_{\rm even}=\frac w2\left[x^2+z^2-
 \frac{(z^2-x^2)(1-z^2)\cos^2\theta}
 {1-x^2\sin^2\theta-z^2\cos^2\theta}\right]\le t^2 \tag{A}
\end{equation}
since $0<x\le z<1$ and $w(x^2+z^2)/2=t^2$. This proves the claimed optimum, including entangled two-site bases.

\subsection{Repetition subspace at any length}

\textbf{Claim.} If $(u,v)$ is an orthonormal pair in $\operatorname{span}\{|0^n\rangle,\allowbreak|1^n\rangle\}$, then $R\le1/2$ at $0\le t\le1/\sqrt2$ for every $n$. At $t=1/\sqrt2$ the maximum is $1/2$ for $n=1,2,3$ and strictly below it for $n\ge4$. Local product rotations and fixed spectator systems preserve the exclusion. This does not test unrestricted tangents to a cat base, concatenations or superpositions over additional words.

\textbf{Proof.} Local phases reduce an orthogonal logical pair to the real pair above. Group the output strings $b,\bar b$ into complementary pairs. Let $a_b=p^{n-|b|}q^{|b|}$, where $|b|$ is Hamming weight, and $w_b=a_b+a_{\bar b}$. These are orthogonal flagged blocks of fixed weights $w_b$. Each block has multipliers $x_b,x_b,z_b$ with $z_b=|a_b-a_{\bar b}|/w_b$, after ordering the more probable output first. Only the pair $0^n,1^n$ has a nonzero transverse multiplier, $x_0=t^n/(p^n+q^n)$. Here $p^n-q^n\ge(p-q)^n=t^n$. Formula (A) proves that balanced opposite phases maximize the ratio, simultaneously in every block. The maximum is
\[
R^{\rm rep}_n
 =\frac12-\sum_{b\in\{0,1\}^n}
       \frac{(pq)^n}{a_b+a_{\bar b}}+\frac{t^{2n}}{2(p^n+q^n)} .
\]
The sum now counts both orientations. For $x=t^2$, simplification at $n=3$ gives
\[
R^{\rm rep}_3-\frac12=\frac{(2x-1)(1+x)^2}{2(1+3x)} .
\]
In particular $R^{\rm rep}_3>t^2$ for $0<x<1/2$, even though it stays below $1/2$. A conjectured $R_n\le t^2$ for \textbf{all} smaller $t$ is false.

At $t=1/\sqrt2$, $pq=1/8$ and $a=\tfrac12\log(p/q)=\log(1+\sqrt2)$. Thus $a_b+a_{\bar b}=2(pq)^{n/2}\cosh((n-2|b|)a)$. For simple symmetric random walk $S_n$ the desired bound becomes
\[
F_n:=\cosh(na)\,\mathbb E\,\operatorname{sech}(a S_n)\ \ge\ 2^{n-1}.
\]
Indeed the subtracted sum is $2^{n-1}(pq)^{n/2}\mathbb E\operatorname{sech}(a S_n)$ and the last positive term is $2^{-n}/[4(pq)^{n/2}\allowbreak\cosh(na)]$. From $\cosh a=\sqrt2$, $\sinh a=1$ one gets $\cosh(2a)=3$, $\cosh(3a)=5\sqrt2$, $\cosh(4a)=17$, and $F_1=1,F_2=2,F_3=4$. For each position $s$ reachable at time $n$,
\[
\frac{\Pr(S_{n+2}=s)}{\Pr(S_n=s)}
 =\frac{(n+1)(n+2)}{(n+2)^2-s^2}\ge\frac{n+1}{n+2}.
\]
For $n\ge2$ the cosh ratio is increasing and at least $17/3$. Therefore $F_{n+2}/F_n\ge(3/4)(17/3)=17/4>4$. This proves strictness from four uses on.

Finally $R$ cannot increase under further receiver processing. Pull any test $Z$ through the adjoint, preserving its numerator in (2) and weakly decreasing the denominator by the two Schwarz inequalities. Depolarization at smaller $t$ is a postprocessing of the boundary channel. Tensoring the output by any fixed spectator state leaves $R$ unchanged since both adding and discarding the spectator are channels. $\square$

\subsection{Removing single sites and entangled pairs from a product base}

For a finite-dimensional channel $\mathcal B$ and a fixed unit input $w$, let $M(\mathcal B,w)$ denote the maximum of the ratio (2) over \textbf{all} unit second vectors. This equals the larger of $1/2$ and the maximum over perpendicular unit vectors. Indeed the direction $w$ contributes $1/2$ and its weighted cross term with a perpendicular direction is half the trace of that transition, hence zero. Zero-eigenvalue columns vanish by complete positivity.

\textbf{Proposition.} For $0\le t\le1/\sqrt2$, $k=1,2$ and every unit $k$-qubit vector $a$,
\[
M(D_t^{\otimes k}\otimes\mathcal B,a\otimes w)=M(\mathcal B,w).
\]
The other channel and the second vector are unrestricted. In particular, a shortest depolarizing violation in this range has no separate pure factor of size one or two in its base vector. Products of arbitrarily many pure singles and entangled pairs as bases are excluded, even for globally entangled second vectors.

\textbf{Proof.} Equality from below follows by choosing the second vector with the same factor $a$, since tensoring both outputs by a fixed state preserves the ratio. For the upper bound it suffices to treat $t=1/\sqrt2$ by postprocessing.

\subsubsection{An endpoint test}

Consider any first factor $\mathcal A$ with full-rank base output of eigenvalues $\nu_i$. In that eigenbasis write $C_{\mathcal A}(z)=\mathcal A(|z\rangle\langle a|)$ and define an operator $F(x)$ by
\[
\langle z,F(x)z\rangle=\sum_{ij}
 \frac{x|C_{\mathcal A}(z)_{ij}|^2}{(1-x)\nu_i+x\nu_j},\qquad 0\le x\le1.
\]
We claim it suffices to verify
\[
F(1/2)\le I/2,\qquad F(1)\le F(1/2)+F'(1/2)/2 .
\]
In fact the derivative $D=F'(1/2)$ lies between zero and $I$. The derivative weight $4\nu_i/(\nu_i+\nu_j)^2$ is at most $1/\nu_j$, and $F(1)\le I$ by taking the trace of the Schur complement of the base output in the positive two-by-two channel block. For a scalar summand $f(x)=x/[(1-x)u+xv]$ with $u,v>0$,
\[
\frac{f(1/2)+(x-1/2)f'(1/2)-f(x)}{(x-1/2)^2}
 =\frac{4u(v-u)}{(u+v)^2((1-x)u+xv)} .
\]
This extends continuously at $1/2$ and is nonincreasing, for either sign of $v-u$. Summing with the nonnegative weights above, the endpoint bound yields
\[
F(x)\le (I-D)/2+xD .
\]

Let $\lambda_i$ be the base eigenvalues of $\mathcal B$, and put $C_{\mathcal B}(z)=\mathcal B(|z\rangle\langle w|)$ in that basis. For any unit second vector $v=\sum_s e_s\otimes z_s$ in an orthonormal basis of the first input, define
\[
x_{ij}=\frac{\lambda_j}{\lambda_i+\lambda_j},\qquad
 y_{ij}=\sum_s e_s C_{\mathcal B}(z_s)_{ij}/\sqrt{\lambda_j}
 \qquad(\lambda_j>0).
\]
The product transition entry with indices $(b,i),(c,j)$ is $\sqrt{\lambda_j}\,C_{\mathcal A}(y_{ij})_{bc}$, with denominator $\nu_b\lambda_i+\nu_c\lambda_j$. Consequently the product ratio is exactly $\sum_{ij}\langle y_{ij},F(x_{ij}) y_{ij}\rangle$. Terms with $\lambda_j=0$ vanish. Write $V$ for the first marginal of $|v\rangle\langle v|$. Then
\[
\sum_{ij}|y_{ij}\rangle\langle y_{ij}|\le V,\qquad
 \sum_{ij}x_{ij}|y_{ij}\rangle\langle y_{ij}|\le M(\mathcal B,w)V.
\]
Indeed testing on a vector $h$ gives the traced Schur complement bound and the definition of $M$, respectively, on $\sum_s\langle h,e_s\rangle z_s$. Taking traces against $(I-D)/2$ and $D$ now gives the upper bound since $M(\mathcal B,w)\ge1/2$ and $\operatorname{Tr}V=1$.

\subsubsection{The endpoint test on two sites}

Set $t=1/\sqrt2$, $p=(1+t)/2$, $q=(1-t)/2$, and let $d=pq=1/8$ denote the odd-parity eigenvalue. On one site with base $|0\rangle$, $F(x)$ is diagonal with entries $x$ and $t^2 x/(q+tx)$. The latter is concave, so both endpoint conditions follow. For two sites take $a=c|00\rangle+s|11\rangle$ by local covariance, with $c=\cos(\theta/2)$, $s=\sin(\theta/2)$ nonnegative. The even base block and its shift are
\[
E=\begin{pmatrix}p^2 c^2+q^2s^2&t^2cs\\t^2cs&q^2c^2+p^2s^2\end{pmatrix},
 \qquad H=E+dI.
\]
The odd base block is $dI$. In the input basis $a,s|00\rangle-c|11\rangle,|01\rangle,|10\rangle$ the operator $F(x)$ is diagonal for every $x$. The base cross terms vanish by the trace, different parities have disjoint transitions, and the two odd directions use distinct odd labels in each orientation. The first endpoint is the ordinary two-use bound at $t^2=1/2$. It remains to check the tangent inequality at $x=1$. The base direction gives exactly $x$.

For the other even direction the transition vanishes on odd parity and has even block
\[
\begin{pmatrix}tcs&t^2s^2\\-t^2c^2&-tcs\end{pmatrix}.
\]
Write $w_0=p^2+q^2$, $r=(t^2\cos^2\theta+t^4\sin^2\theta)^{1/2}$ and denote the two eigenvalues of $E$ by $h=(w_0+r)/2$ and $b=(w_0-r)/2$. In the eigenbasis ordered as $h,b$, the off-diagonal magnitudes at $(b,h)$ and $(h,b)$ are respectively
\[
\frac{t^2}2(t/r+1),\qquad \frac{t^2}2(t/r-1).
\]
Indeed the diagonalizing real rotation has double-angle cosine $t\cos\theta/r$ and sine $t^2\sin\theta/r$. The rotated symmetric off-diagonal entry is $-t^3/(2r)$ and the antisymmetric part is unchanged. The diagonal entries have linear weights. For the two off-diagonal entries the scalar tangent-gap formula at $x=1$ gives a nonnegative sum precisely when
\[
b(t/r+1)\ge h(t/r-1),
\]
which reduces to $w_0\ge t$.

For either odd direction put $y=(c,s)^T$, $z=(s,c)^T$ and $B_0=4c^2s^2$. The transition for $|01\rangle$ consists of the row $tp\, y^T$ from the even sector to $01$ and the column $tq\,z$ from $10$ to the even sector. Interchange the odd labels for $|10\rangle$. Therefore the common diagonal entry is
\[
F_o(x)=t^2x\left[
 p^2 y^T((1-x)dI+x E)^{-1}y+
 q^2 z^T((1-x)E+xdI)^{-1}z\right].
\]
Direct inversion gives
\[
F_o(1)=2-2t+\frac{(2t-1)B_0}{1+4B_0},\qquad
 F_o'(1/2)=1-2t\,\frac{2+B_0+B_0^2}{(2+B_0)^2}.
\]
For details, $\det E=(1+4B_0)/64$, $\det H=(2+B_0)/16$ and $\operatorname{Tr}H=1$. With
\[
P=p^2y^T H^{-1}y=\frac{1+t+(t+1/2)B_0}{2+B_0},
 \qquad Q=q^2z^T H^{-1}z=1-P,
\]
we have $F_o(1/2)=1/2$. Differentiation and $H^{-2}=(H^{-1}-I)/\det H$ give $F_o'(1/2)=2[Q+d(P-Q-t)/\det H]$. Finally
\begin{equation*}
\begin{aligned}
 &(1+4B_0)(2+B_0)^2\big(1/2+F_o'(1/2)/2-F_o(1)\big)\\
 &\qquad=(6t-4)+(23t-16)B_0+(21t-13)B_0^2+(2t-3)B_0^3>0.
 \end{aligned}
\end{equation*}
Indeed $0\le B_0\le1$ and the last two terms together are at least $(23t-16)B_0^2$. This verifies the second endpoint in every direction and proves the result. $\square$

\subsection{An exact three-use violation}

Consider $D_t(A)=t A+(1-t)\operatorname{Tr}(A)I/2$, $0<t<1$. Put $p=(1+t)/2$, $q=(1-t)/2$, $w=pq$ and $x=t^2$. Here $q$ denotes a computational-basis flip probability. The total Pauli error probability is $3(1-t)/4$.

Use the two normalized states
\[
u=(|001\rangle+|010\rangle+|100\rangle)/\sqrt3,\qquad
 v=(|110\rangle+|101\rangle+|011\rangle)/\sqrt3 .
\]
Let $\rho=D_t^{\otimes3}(|u\rangle\langle u|)$ and $C=D_t^{\otimes3}(|v\rangle\langle u|)$. In an eigenbasis of $\rho$, with eigenvalues $\lambda_i$, the transition ratio is $R=\sum_{ij}|C_{ij}|^2/(\lambda_i+\lambda_j)$.

The base output preserves Hamming weight, and the transition raises it by one. This follows from the single-site action, which sends a computational-basis projector to a diagonal state with probabilities $p,q$ of retaining and flipping the bit, and multiplies off-diagonal matrix units by $t$. Label the weight-one basis by the position of the one, and the weight-two basis by the position of the zero.

The extreme eigenvalues at weights zero and three are $p^2q$ and $pq^2$, respectively. At weight one the diagonal entries are $p(p^2+2q^2)/3$ and the off-diagonal entries are $px/3$. Indeed the latter require two unequal bits and one unchanged spectator. Weight two interchanges $p,q$. A three-by-three matrix with diagonal $a$ and off-diagonal $b$ acts by $a+2b$ on the symmetric vector and $a-b$ on its two-dimensional orthogonal complement. These are precisely the permutation sectors needed here.

The first and last transition blocks have all entries $2tw/3$. In each case there are two choices of the common occupied site in the original pair of strings. The middle block has diagonal $t^3/3$ because complementary strings differ at all three bits. Off its diagonal the added bit contributes $t$ and the two spectators can both stay or both flip, giving $t(p^2+q^2)/3$. Its two amplitudes on the symmetric and orthogonal sectors are therefore $t(1+2x)/3$ and $-2tw/3$. The sums of the two corresponding base eigenvalues are $(1-w+2x)/3$ and $w$. The middle block contributes
\[
\frac{4x(1+2x)^2}{9(1+3x)}+\frac{2x(1-x)}9 .
\]
Only the symmetric vectors contribute at the two ends, with denominators $p(1+q+2x)/3$ and $q(1+p+2x)/3$. Their combined contribution is
\[
4xw\left(\frac q{1+q+2x}+\frac p{1+p+2x}\right)
 =\frac{6x(1-x^2)}{9+23x+16x^2}.
\]
Adding yields the exact identity
\[
2R-1=
 \frac{320x^5+776x^4+752x^3+195x^2-234x-81}
      {9(1+3x)(16x^2+23x+9)} .
\]
The numerator has one positive root $x_*$ by the sign rule and its opposite signs at zero and one. At $x=1/2$ we get $R=1/2+13/4410$. The numerator there is $13/4$ and its derivative is $1013$. Its second derivative is positive on the positive axis, so even at $x=0.4968$ its value is at least $13/4-1013(0.0032)>0$.

Consequently the quadratic test certifies positive quantum capacity for all $t>\sqrt{x_*}$ through the positive-capacity implication. The root is the exact crossing for this pair. The test supplies no zero-capacity conclusion below it. The word length three refers to the transition used in the criterion. Obtaining positive coherent information may require a much longer code.

\subsection{A stronger three-use certificate with integer entries}

The two equal-weight rays above admit a small improvement by adding the remaining basis vector of each parity. We give an integer verification at total Pauli error probability
\[
p_{\rm err}=\frac{11069611}{50000000}=0.22139222,\qquad
 t=1-\frac43 p_{\rm err}=\frac{26430389}{37500000}.
\]
In increasing binary order from $000$ to $111$ use the unnormalized column vectors
\[
U=(0,52,52,0,52,0,0,5)^T,\qquad
 V=(-5,0,0,72,0,72,72,0)^T .
\]
They are orthogonal by parity. Use $Z=W^T$, where
\[
W=\begin{pmatrix}
 0&-596&-596&0&-596&0&0&-42\\
 2727&0&0&-182&0&-182&-355&0\\
 2727&0&0&-182&0&-355&-182&0\\
 0&11241&11241&0&-1731&0&0&1147\\
 2727&0&0&-355&0&-182&-182&0\\
 0&11241&-1731&0&11241&0&0&1147\\
 0&-1731&11241&0&11241&0&0&1147\\
 -1510&0&0&11601&0&11601&11601&0
 \end{pmatrix}.
\]
The matrix commutes with permutations of the three sites and switches parity. For $a=26430389$, $b=37500000$, set $s=(2b)^3$ and $\mathcal L=sD_t^{\otimes3}$. To compute $\mathcal L(M)$ by integers, successively apply the following update to every entry for masks $h=1,2,4$, reading the old matrix throughout each update. Indices start at zero and $\oplus$ denotes bitwise exclusive or.
\[
M'_{ij}=2aM_{ij}+(b-a)\,\mathbf 1_{\text{bits of }i,j\text{ at }h\text{ agree}}
                 (M_{ij}+M_{i\oplus h,j\oplus h}).
\]
The rule is the single-site depolarizing map multiplied by $2b$. Direct substitution gives
\begin{equation*}
\begin{aligned}
 G&=V^T\mathcal L(W)U=65714275273068378695787947399544,\\
 H&=\operatorname{Tr}\bigl[\mathcal L(UU^T)(W^TW+WW^T)\bigr]\\
  &=1314261630644522284192395078794005920.
 \end{aligned}
\end{equation*}
In particular $V^TV=15577$ and
\[
2G^2-15577sH=37534797622256885176675062671705427571469216303942815872>0 .
\]
For $u=U/\|U\|$ and $v=V/\|V\|$, self-adjointness of depolarization gives the lower bound $R(u,v)\ge G^2/(15577sH)>1/2$. The norm of $U$ cancels. This proves positive unassisted capacity at the displayed error probability by the quadratic criterion. For larger visibility $t'$ one obtains $D_t$ by following $D_{t'}$ with $D_{t/t'}$, so the claim holds throughout $0\le p_{\rm err}\le0.22139222$. This is a lower bound on the first error probability where capacity vanishes. It implies no optimality of the two rays, the observable, or the block length.

The normalized Choi state of $D_t$ is locally equivalent to the two-qubit Werner state of visibility $t$. Its nontrivial qubit reflections have CHSH maximum $2\sqrt2\,t$~\cite{HHH95}, by orthogonality of the sum and difference of two unit Bloch vectors. A trivial reflection commutes with the other one and cannot give a violation. Thus for $26430389/37500000\le t\le1/\sqrt2$ these states have no single-copy CHSH violation, yet admit positive one-way distillation rates in each direction by the channel-to-state argument and symmetry. The restriction to CHSH matters: throughout this entire interval these states already violate Bell inequalities with more settings \cite{Des23,DBV17}; the point is that single-copy CHSH violation is not necessary for one-way distillability.

\subsection{Independent rational verification via two-by-two spin blocks}

For an independent verification of the same violation (evaluating the optimized Sylvester witness rather than the rounded integer matrix $W$ of Section~6.5), put $t=26430389/37500000$, corresponding to total Pauli error $11069611/50000000=0.22139222$. Take the normalized rays of
\[
u_0=52(|001\rangle+|010\rangle+|100\rangle)+5|111\rangle,\qquad
 v_0=72(|011\rangle+|101\rangle+|110\rangle)-5|000\rangle.
\]
They have opposite parities. Here is a certificate using rational arithmetic on matrices of size at most two after decomposition. For $l=3,1$ put $r=(3-l)/2$, $m_3=1$, $m_1=2$ and $d_a=\binom la$. Use $p=(1+t)/2$, $q=(1-t)/2$. Define
\[
H_l(h,j)_{ab}
 =\frac{1}{d_a}\sum_{i,k=0}^3 h_i j_k
 [z^iw^k U^a V^b]\,(pq)^r(1+zw)^{2r}
 \left[p+qzw+tzU+twV+(q+pzw)UV\right]^l .
\]
Here $h_i,j_i$ are real amplitudes \textbf{per word} of weight $i$. Indeed the one-site image of the product generating matrix has entries $p+qzw,tw,tz,q+pzw$ in row order and determinant $pq(1+zw)^2$. Its third tensor power acts on the symmetric cube once and on the defining representation times the determinant twice. In each symmetric power use the unnormalized sum of words at each weight as a basis, of squared norms $d_a$. Testing on the row and column sums gives the coefficient above. Dividing by the squared row norm converts it to the matrix of the operator.

Put $h=(0,52,0,5)$, $j=(-5,0,72,0)$, $\rho_l=H_l(h,h)$ and $C_l=H_l(j,h)$. For each of the two row parities $I$ let $J$ be the opposite column parity in $\{0,\ldots,l\}$. Write
\[
A=(\rho_l)_{II},\quad B=(\rho_l)_{JJ},\quad D=(C_l)_{IJ}.
\]
Compute $W_{IJ}$ by $AW_{IJ}+W_{IJ}B=D$. For scalar blocks this is division by $A+B$. For two-by-two blocks the characteristic polynomial of $B$ gives
\[
W_{IJ}=(A^2+\operatorname{Tr}(B) A+\det(B)I_2)^{-1}
             (AD+D\operatorname{adj} B).
\]
In fact left multiplication of the equation by $A$ and addition of the equation right multiplied by $\operatorname{adj}B$ yields the formula. The inverse exists since $A,B$ are similar to positive definite matrices.

With $W$ assembled from these opposite-parity blocks and zero elsewhere, the rational check is
\[
\frac{2576179}{10^{15}}
 <
 \frac{1}{15577}\sum_{l\in\{3,1\}}m_l
   \sum_{a,b=0}^l\frac{d_a}{d_b}(C_l)_{ab}W_{ab}
   -\frac12
 <\frac{2576180}{10^{15}}.
\]
The middle expression is exactly $R-1/2$. The weights $d_a/d_b$ implement the Hilbert--Schmidt pairing in the chosen bases. The squared norm of $u_0$ cancels between the two transition factors and the inverse Sylvester operator, leaving only $\|v_0\|^2=15577$. This proves positivity at the displayed error probability and thus also at every smaller nonnegative error probability by postprocessing. The untilted pair fails the test at this same point by the preceding polynomial.

\section{Asymptotics of adjacent equatorial Dicke states}\label{sec:7}

\subsection{The limiting threshold}

Write $|D_k^n\rangle$ for the normalized equal superposition of binary words of weight $k$. Put $k=\lfloor n/2\rfloor$ and let $R_n(t)$ be the transition ratio for $u=|D_k^n\rangle$, $v=|D_{k+1}^n\rangle$ through $D_t^{\otimes n}$.

\textbf{Proposition.} For $k=\lfloor n/2\rfloor$ and each fixed $0<t<1$ (extended to any bounded offset $m=k-n/2$ in Section~7.2),
\[
2R_n(t)=1+\frac1n\left(\frac{t^2}{1-t^2}-\frac{1-t^2}{t^2}\right)+o(n^{-1}).
\]
In particular the crossing of $1/2$ for this family converges to $1/\sqrt2$. The limiting value of the ratio alone would give no information about the crossing. The assertion concerns one adjacent pair per block length, with no conclusion for general symmetric superpositions.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\footnotesize, x=0.94cm, y=0.96cm]

\begin{scope}[shift={(0, 5.20)}]
  \node[anchor=west, font=\bfseries\footnotesize] at (0.00, 4.12) {(a) Adjacent equatorial Dicke crossings $t_n$ vs.\ $1/\sqrt{2}$};

  \fill[holdsLight] (0, 0) rectangle (12.60, 1.036);
  \fill[openGray]   (0, 1.036) rectangle (12.60, 3.65);

  \foreach \yt/\yl in {0.000/0.702, 0.811/0.706, 1.622/0.710, 2.433/0.714, 3.244/0.718} {
    \draw[black!14, very thin] (0,\yt) -- (12.60,\yt);
    \draw[black!70, thin] (-0.10,\yt) -- (0,\yt);
    \node[anchor=east, font=\scriptsize] at (-0.14,\yt) {\yl};
  }
  \foreach \xn/\xl in {0.394/1, 1.181/3, 1.969/5, 3.544/9, 5.906/15, 8.269/21, 12.206/31} {
    \draw[black!14, very thin] (\xn,0) -- (\xn,3.65);
    \draw[black!70, thin] (\xn,0) -- (\xn,-0.10);
    \node[anchor=north, font=\scriptsize] at (\xn,-0.12) {\xl};
  }

  \draw[black!75, dashed, line width=0.95pt] (0, 1.036) -- (12.60, 1.036);
  \node[anchor=south east, font=\scriptsize, fill=openGray!90, inner sep=1.2pt] at (12.48, 1.09) {$t_0 = 1/\sqrt{2} \approx 0.707107$ (one-use boundary $p_0$)};
  \node[anchor=east, font=\scriptsize\bfseries, text=holdsDark] at (12.42, 0.45) {Beats $p_0$ ($t < 1/\sqrt{2}$, $p_{\mathrm{err}} > p_0$)};

  \draw[navyLine, dashed, line width=1.15pt]
    plot[smooth] coordinates {(5.513,3.595) (5.906,3.425) (6.694,3.145) (8.269,2.742) (9.844,2.470) (12.206,2.192) (12.600,2.156)};
  \node[anchor=west, font=\scriptsize, text=navyLine] at (7.35, 3.16) {Asymptotic $t_0 + \tfrac{1}{4\sqrt{2}\,n}$ (\S\ref{sec:7})};

  \draw[crimsonLine, line width=1.25pt]
    (0.394,1.036) -- (0.788,1.036) -- (1.181,0.570) -- (1.575,1.531) -- (1.969,1.514) --
    (2.756,2.105) -- (3.544,2.403) -- (4.331,2.515) -- (5.906,2.472) -- (8.269,2.244) -- (12.206,1.947);
  \foreach \px/\py in {0.394/1.036, 0.788/1.036, 1.575/1.531, 1.969/1.514, 2.756/2.105, 3.544/2.403, 4.331/2.515, 5.906/2.472, 8.269/2.244, 12.206/1.947} {
    \fill[crimsonLine] (\px,\py) circle (1.9pt);
  }
  \node[star, star points=5, star point ratio=2.25, fill=holdsDark, draw=black, line width=0.6pt, inner sep=2.2pt] at (1.181, 0.570) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=holdsDark] at (1.42, 0.52) {$n=3$: $t_* \approx 0.7048134$};

  \draw[black!80, line width=0.8pt] (0,0) rectangle (12.60,3.65);
  \node[rotate=90, anchor=south, font=\footnotesize] at (-0.98, 1.825) {Crossing visibility $t_n$};
  \node[anchor=north, font=\footnotesize] at (6.30, -0.45) {Block length $n$};
\end{scope}

\begin{scope}[shift={(0, 0)}]
  \node[anchor=west, font=\bfseries\footnotesize] at (0.00, 3.90) {(b) Rescaled second-order deficit $n^2(1 - 2R_n(1/\sqrt{2})) \to 2$};

  \fill[holdsLight] (0, 0) rectangle (12.60, 0.583);
  \fill[openGray]   (0, 0.583) rectangle (12.60, 3.50);

  \foreach \yt/\yl in {0.583/0.0, 1.231/0.5, 1.880/1.0, 2.528/1.5, 3.176/2.0} {
    \draw[black!14, very thin] (0,\yt) -- (12.60,\yt);
    \draw[black!70, thin] (-0.10,\yt) -- (0,\yt);
    \node[anchor=east, font=\scriptsize] at (-0.14,\yt) {\yl};
  }
  \foreach \xn/\xl in {0.394/1, 1.181/3, 1.969/5, 3.544/9, 5.906/15, 8.269/21, 12.206/31} {
    \draw[black!14, very thin] (\xn,0) -- (\xn,3.50);
    \draw[black!70, thin] (\xn,0) -- (\xn,-0.10);
    \node[anchor=north, font=\scriptsize] at (\xn,-0.12) {\xl};
  }

  \draw[black!65, thin] (0, 0.583) -- (12.60, 0.583);
  \draw[navyLine, dashed, line width=1.1pt] (0, 3.176) -- (12.60, 3.176);
  \node[anchor=north west, font=\scriptsize\bfseries, text=navyLine] at (0.28, 3.10) {Exact limit $2$: $2R_n(1/\sqrt{2}) = 1 - 2/n^2 + o(n^{-2})$ ($n=201 \Rightarrow 1.92$)};

  \draw[crimsonLine, line width=1.25pt]
    (0.394,0.583) -- (0.788,0.583) -- (1.181,0.515) -- (1.575,0.705) -- (1.969,0.743) --
    (2.756,1.142) -- (3.544,1.534) -- (4.331,1.845) -- (5.906,2.225) -- (8.269,2.475) -- (12.206,2.657);
  \foreach \px/\py in {0.394/0.583, 0.788/0.583, 1.575/0.705, 1.969/0.743, 2.756/1.142, 3.544/1.534, 4.331/1.845, 5.906/2.225, 8.269/2.475, 12.206/2.657} {
    \fill[crimsonLine] (\px,\py) circle (1.9pt);
  }
  \node[star, star points=5, star point ratio=2.25, fill=holdsDark, draw=black, line width=0.6pt, inner sep=2.2pt] at (1.181, 0.515) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=holdsDark] at (1.52, 0.27) {$n=3$: $-13/245 \approx -0.053$ (strictly below $0$)};

  \draw[black!80, line width=0.8pt] (0,0) rectangle (12.60,3.50);
  \node[rotate=90, anchor=south, font=\footnotesize] at (-0.98, 1.75) {$n^2(1 - 2R_n(1/\sqrt{2}))$};
  \node[anchor=north, font=\footnotesize] at (6.30, -0.45) {Block length $n$};
\end{scope}

\end{tikzpicture}
\caption{Exact behavior of adjacent equatorial Dicke pairs $(|D_{\lfloor n/2\rfloor}^n\rangle,\allowbreak |D_{\lfloor n/2\rfloor+1}^n\rangle)$ through $D_t^{\otimes n}$ at plotted block lengths $n \in \{1,2,3,4,5,7,9,11,15,21,31\}$. \textbf{(a)}~Crossing visibility $t_n$ solving $2R_n(t_n)=1$: within the checked range $n \le 31$, only $n=3$ dips strictly below $t_0=1/\sqrt{2}$ (star at $t_*\approx 0.7048134$), whereas every $4 \le n \le 31$ lies strictly above $t_0$ and the sequence approaches $t_0+1/(4\sqrt{2}\,n)+o(n^{-1})$ from above for large~$n$. \textbf{(b)}~Rescaled deficit $n^2(1-2R_n(1/\sqrt{2}))$ (negative only at $n=3$, strictly positive for $4 \le n \le 31$, with slight even/odd parity oscillation) approaching the exact limit~$2$ proved in Section~\ref{sec:7}.}
\label{fig:dicke}
\end{figure}

\subsubsection{Exact coefficient formula}

Let $p=(1+t)/2$, $q=(1-t)/2$. For formal variables $z,w$ the one-site channel applied to $(|0\rangle+z|1\rangle)(\langle0|+w\langle1|)$ gives
\[
M=\begin{pmatrix}p+qzw&tw\\tz&q+pzw\end{pmatrix},
 \qquad \det M=pq(1+zw)^2.
\]
By the two-dimensional Schur--Weyl decomposition, $M^{\otimes n}$ acts in block $r$, $0\le r\le\lfloor n/2\rfloor$, by $(\det M)^r\operatorname{Sym}^l M$ with $l=n-2r$ and multiplicity $d_r=\binom nr-\binom n{r-1}$, taking $\binom n{-1}=0$. Use normalized Dicke vectors in the symmetric power. The block entry from column $b$ to row $a$ for the image of $|D_i^n\rangle\langle D_j^n|$ is
\[
\frac{[z^i w^j U^a V^b]\,(pq)^r(1+zw)^{2r}
 [p+qzw+tzU+twV+(q+pzw)UV]^l}
 {\sqrt{\binom ni\binom nj\binom la\binom lb}} .
\]
Indeed the generating input and the testing row and column generate normalized Dicke vectors with the square roots of precisely these binomials. This vanishes unless $i-j=a-b$.

Use centered midpoint coordinates $K=(i+j-n)/2$, $A=(a+b-l)/2$, $d=i-j=a-b$, and denote the entry by $F_r(K,A,d)$. Write $K_0=k-n/2$. For edges $b=0,\ldots,l-1$ set $A=b+1/2-l/2$, $X=(K_0+1/2,A)^T$ and
\[
C=F_r(X_1,X_2,1),\qquad
 f_{\eta,\xi}=F_r(X_1+\eta/2,X_2+\xi/2,0),\qquad \eta,\xi\in\{-1,1\}.
\]
Thus $C$ is a nonnegative transition entry and $f_{-,\pm}$ are its adjacent base eigenvalues. Put $B=(f_{-,-}+f_{-,+})/2$ and $H=\sum_{\eta,\xi} f_{\eta,\xi}/4$. All sums over edges below include the multiplicity $d_r$. Then
\[
2R_n=\sum C^2/B=2\sum C-\sum B+\sum B(C/B-1)^2 .
\]

\subsubsection{Uniform central expansion}

Fix a sufficiently large constant $L$ and work on
\[
|l-nt|\le L\sqrt{n\log n},\qquad |A|\le L\sqrt{n\log n}.
\]
We first obtain the following simultaneous expansion, with a common term $L_r(X)$ independent of which of the five entries is taken. Set
\[
M_r=\frac{4tn}{l(n-tl)}
     \begin{pmatrix}(l/n)^2&-l/n\\-l/n&1\end{pmatrix},
 \qquad h_r=\frac1{tl}-\frac1n,\qquad g=M_r X .
\]
For $e=(\eta/2,\xi/2)^T$ the formulas are
\[
\log f_{\eta,\xi}=L_r(X)-g^T e-\tfrac12 e^T M_r e+o(1/n),
 \qquad
 \log C=L_r(X)-h_r/2+o(1/n).
\]

To prove them, normalize the coefficient polynomial by its value at one. In $(K,A,d)$ this is the probability law of a sum. There are $2r$ independent symmetric contributions $(\pm1/2,0,0)$ and $l$ further independent contributions with these probabilities per point:
\[
\begin{array}{c|c}
 \text{points}&\text{probability per point}\\ \hline
 \pm(1/2,1/2,0)&p/[2(1+t)]\\
 \pm(1/2,-1/2,0)&q/[2(1+t)]\\
 \pm(0,0,1)&t/[2(1+t)] .
 \end{array}
\]
The covariance is block diagonal with blocks
\[
\Sigma=\tfrac14
 \begin{pmatrix}n-lt/(1+t)&lt/(1+t)\\lt/(1+t)&l/(1+t)\end{pmatrix},
 \qquad \sigma_d^2=lt/(1+t).
\]
The centered lattice is a translate of the one generated by $(1,0,0),(0,1,0),(1/2,1/2,1)$, of covolume one. The differences of support points of the second law generate this entire lattice. Its characteristic function therefore has modulus one only at dual lattice points. This matters when comparing odd and even $d$.

Here are details of the three-dimensional lattice local limit expansion (in the spirit of Bhattacharya--Rao~\cite{BR76}) used in the ratios. Write $s=(K,A,d)$, $\Sigma_*=\operatorname{diag}(\Sigma,\sigma_d^2)$ and $G_r$ for the centered normal density with that covariance. For the five lattice points in question the probability has logarithm
\[
\log G_r(s)+n^{-1}P_r(s/\sqrt n)+o(1/n),
\]
where $P_r$ is a polynomial of bounded degree with uniformly bounded coefficients. To see this, integrate the characteristic function over a dual fundamental cell centered at zero. Away from a fixed small ball its modulus is exponentially small since $l$ is a positive fraction of $n$. Near zero rescale frequency by $1/\sqrt n$. The covariance divided by $n$ is uniformly positive definite. The integrand in absolute value is bounded by $\exp(-c|v|^2)$ in rescaled frequency $v$. Beyond $|v|=\log n$ this costs less than any fixed inverse power. On the remaining ball expand the logarithm of each of the two characteristic functions at zero. Both laws are symmetric, so after the quadratic term the powers are $n^{-j}$ times even homogeneous polynomials of degree $2j+2$, with coefficients bounded uniformly in $l/n$. Taylor expansion through $j=J$ has remainder bounded by $C_J n^{-J-1}|v|^{2J+4}$. Exponentiating after removing the Gaussian and integrating term by term gives
\[
G_r(s)\left[1+\sum_{j=1}^J n^{-j}P_{j,r}(s/\sqrt n)\right]+O_J(n^{-3/2-J-1}).
\]
Indeed Gaussian derivatives give the polynomials. The exponential series remainder inside the integral is bounded by $n^{-J-1}$ times a fixed polynomial in $|v|$ times a decaying Gaussian, since the first correction is $O((\log n)^4/n)$. On the stated window $G_r(s)\ge c' n^{-3/2-C_L}$. Choose $J>C_L+2$ before taking logarithms. The terms of order two and higher in $1/n$ are then $o(1/n)$ relatively, proving the log expansion. The correction $n^{-1}P_r(s/\sqrt n)$ changes by $o(1/n)$ between any of the five points since their differences are bounded.

For $m=n,l$ the logarithm of $\binom m{m/2+v}$ has quadratic part $-2v^2/m$, up to a constant and a remainder changing by $o(1/n)$ under bounded shifts on this window. This follows directly from the adjacent-binomial ratio, or Stirling expansion with the gamma interpolation for half steps. The paired denominator logarithms averaged over the two ends thus contribute, after subtraction, $2K^2/n+2A^2/l+(1/n+1/l)d^2/2$ up to a common term and $o(1/n)$. Therefore the effective precision matrix is $\Sigma^{-1}-\operatorname{diag}(4/n,4/l)=M_r$, and the remaining precision is $1/\sigma_d^2-1/n-1/l=h_r$. Expanding at $X$ proves the two log formulas.

\subsubsection{Summation and cancellation}

For input weight $k$ or $k+1$, the probability of block $r$ is
\[
d_r(pq)^r\sum_{a=0}^l p^{l-a}q^a .
\]
Indeed the block projection pulls back through the adjoint to an operator commuting with collective rotations. Its compression to the symmetric input space is scalar, so we may evaluate it on $|0^n\rangle$. The displayed probability is bounded by $\binom nr p^{n-r}q^r/(1-q/p)$. Also the total output weight $r+a$ has the distribution of a fixed input word of that weight class passed through independent bit flips of probability $q$. This follows by evaluating the diagonal output measurement, which sees no input coherences. Its mean differs from $n/2$ by at most one and its variance is $npq$. In particular the centered coordinate $a-l/2$ equals the total output weight minus $n/2$.

Binomial and bounded-sum concentration therefore make the mass outside the stated window $O(n^{-10})$ for large enough fixed $L$, including any bounded shifts. Missing endpoints $a=0,l$ also have negligible total mass since typically $l\sim nt$. In particular $\sum B=\sum H=1+O(n^{-10})$. By positivity of the channel on the two-dimensional input block, $C^2\le f_{-,-} f_{+,+}$. Hence $C^2/B\le2 f_{+,+}$ and $2C\le f_{-,-}+f_{+,+}$. These bounds control all three sums in the identity for $2R_n$, including the tails of the squared term.

On the central window $\|g\|=O(\sqrt{\log n/n})$. Expanding the exponentials and averaging the four corners cancels the linear terms, giving uniformly
\[
C/H=1-h_r/2+\big(\operatorname{Tr} M_r-\|g\|^2\big)/8+o(1/n),
 \qquad
 (C/B-1)^2=g_1^2/4+o(1/n).
\]
For the second identity, averaging only the two lower-input corners leaves $+g_1/2$ in $B/\exp L_r(X)$ to first order.

For either of the edge weights $B,H$, the second moment of $A$ is $npq+O(\sqrt n)$ by the output-weight law and a bounded shift. The same estimate holds on the central window. There
\[
n M_r=M_\infty+O(\sqrt{\log n/n}),\qquad
 M_\infty=\frac1{pq}\begin{pmatrix}t^2&-t\\-t&1\end{pmatrix},
 \qquad n h_r\to t^{-2}-1 .
\]
Since $X_1$ is bounded, the weighted sum of $n gg^T$ tends to $pq$ times the outer product of the second column of $M_\infty$ with itself, precisely $M_\infty$. Thus in the sum for $C$ the trace term cancels to order $1/n$. The squared term contributes $(M_\infty)_{11}/(4n)+o(1/n)$. Substitution gives
\[
2R_n=1-\frac{t^{-2}-1}{n}+\frac{t^2}{4pq\,n}+o(1/n),
\]
as claimed.

Finally $R_n(t)$ is nondecreasing in $t$ by the Schwarz inequalities for receiver postprocessing, since $D_{t_1}$ is a postprocessing of $D_{t_2}$ for $0<t_1<t_2$. Equivalently pull each variational test back through the adjoint, preserving its numerator and weakly decreasing the denominator. At each fixed $t$ strictly below or above $1/\sqrt2$ the first correction has the corresponding strict sign for large $n$. Bracketing by any two such points proves convergence of the crossing to $1/\sqrt2$. This expansion does not decide from which side the crossings approach that value. $\square$

\subsection{The side and rate of convergence}

In fact for any bounded $m=k-n/2$ and $t_0=1/\sqrt2$, the crossing $t_n$ of this adjacent pair satisfies
\[
t_n=t_0+\frac1{4\sqrt2\,n}+o(n^{-1}).
\]
Thus the three-use improvement does not persist at large lengths in this family. We give the details because a first-order expansion of the ratio at $t_0$ has zero coefficient.

Use the same notation as for the limiting threshold and set
\[
c=m+1/2,\qquad \nu=t^{-2}-1,\qquad
 L_*=l+1,\qquad U=L_*/t-n,\quad V=2A/t.
\]
Here $U,V$ are real edge coordinates. Throughout this calculation $t=t_0+O(n^{-1})$, so $\nu=1+O(n^{-1})$. All central approximations above are uniform in the stated windows in $l,A$, also for these $t$ and bounded $m$. Indeed the step probabilities stay bounded below on their fixed supports, the scaled covariance stays uniformly positive, the characteristic function bound away from the dual lattice is uniform by compactness, and the concentration constants can be chosen uniformly.

Let
\[
S_b=\sqrt{(l-b)(b+1)}=\tfrac12\sqrt{L_*^2-4A^2},
 \qquad s=\sqrt{(n-k)(k+1)}=\tfrac12\sqrt{(n+1)^2-4c^2}.
\]
Define a trial observable by its real edge entries
\[
w=\frac{2S_b}{tn}\left(1-\frac Un+\frac Vn\right).
\]
Completing the square gives the exact decomposition
\[
2R_n=2\sum Cw-\sum B w^2+\sum B(C/B-w)^2 .
\]
This isolates the part requiring local estimates in a square. For that part the previous log expansion already suffices. Indeed averaging the two lower corners and inverting gives
\[
C/B=1-g_1/2-h_r/2+
  (\operatorname{Tr}M_r+g_1^2-g_2^2)/8+o(n^{-1}).
\]
Here $-g_1/2=2t(A-lc/n)/(n-tl)$ and $g_2=-(n/l)g_1$. On the central window this yields
\[
C/B=1+\frac Vn-\frac{2m}n+\frac{UV-V^2/2}{n^2}+o(n^{-1}).
\]
In detail $-g_1/2=V/n-2c/n+UV/n^2+o(n^{-1})$, the trace and $h_r$ terms together give $1/n+o(n^{-1})$, and $(g_1^2-g_2^2)/8=-V^2/(2n^2)+o(n^{-1})$. Expanding $2S_b/(tn)=\sqrt{(1+U/n)^2-(V/n)^2}$ now gives
\[
C/B-w=-2m/n+U^2/n^2+o(n^{-1}).
\]
The trial entries are bounded globally. The same positivity and concentration bounds used above control all tails.

\subsubsection{Two elementary edge laws}

For expectations under $B$ include the exterior edges $b=-1,l$ with half the mass of the corresponding endpoint and set $S_b=w=0$ there. This makes $B$ a probability law without changing the sum of $Bw^2$. Equivalently sample the base output block and magnetic number $J_z=a-l/2$ and put $A=J_z\pm1/2$ with a fair independent sign. Let $P$ be the law on actual edges with weights $S_b C/(ts)$, again counting multiplicity. Indeed, writing $J_+$ for the collective weight-raising operator and $J_-=J_+^\dagger$, tracing $C$ against $J_-$ gives $ts$, since the channel adjoint scales $J_-$ by $t$. Likewise
\[
\mathbb E_P V=2c
\]
because $(J_zJ_-+J_-J_z)/2$ has entries $A S_b$, and its terms on the same site cancel, leaving only two-site terms scaled by $t^2$.

Write $\mathbb E$ for expectation under $B$. Its marginal on $l$ follows from the earlier block law. If $N=n+1$ and $T=N-2\operatorname{Bin}(N,q)$, the mass at $L_*=l+1$ is
\[
\frac{L_*}{Nt}\Pr(T=L_*)\left[1-(q/p)^{L_*}\right].
\]
Consequently for any fixed polynomial $f$,
\[
\mathbb E f(U)=\mathbb E_T[(1+Z/N) f(1+Z)]+O(e^{-\epsilon n}),
 \qquad Z=T/t-N
\]
for some $\epsilon>0$, by binomial concentration. The first three centered moments of $Z$ are $0,\nu N,-2\nu N$, and the fourth is $3\nu^2 N^2+O(n)$. Thus, up to exponentially small errors for the first two equalities,
\[
\mathbb E U=1+\nu,\quad \mathbb E U^2=\nu n+1+\nu,\quad
 \mathbb E U^3=O(n),\quad \mathbb E U^4=3n^2+o(n^2).
\]
The fourth moment uses $\mathbb E_T|Z|^5=O(n^{5/2})$ from concentration. In particular the squared remainder in the decomposition of $2R_n$ is
\[
\sum B(C/B-w)^2=(3-4m+4m^2)n^{-2}+o(n^{-2}).
\]
The uniform little-oh may be squared here by Cauchy--Schwarz and the fourth-moment bound.

For the mixed moments we condition on $l$. The normalized channel into that spin block is covariant, as the probability of the block is constant on the symmetric input space. Its adjoint takes the output spin components to a common scalar $\alpha_l$ times their input counterparts, and takes $4J_z^2$ to an affine function of the corresponding input $4J_z^2$. To see this, apply the channel to $|0^n\rangle$ and rotate. The output is axially symmetric, so on rotated product vectors the first moment is linear in the axial cosine and the second moment is affine in its square. The input moments have the same forms with nonzero leading coefficients for $n\ge2$. Expectations on all rotated product vectors determine an operator on the symmetric space by polynomial coefficient extraction.

At the pole $|0^n\rangle$ the block has weights proportional to $(q/p)^a$ for $0\le a\le l$. Hence, on blocks with $l\ge nt/2$,
\[
\alpha_l=\frac{L_*-1/t}{n}+O(e^{-\epsilon n}),
 \qquad H_l:=\mathbb E_{\rm pole}[4J_z^2\mid l]
          =L_*^2-2L_*/t+O(1).
\]
This follows by using the mean occupation number $q/t$ of the geometric law and its bounded variance, with exponentially small truncation error. Since $J_-$ also scales by $\alpha_l$, the marginal of $P$ on the block is that of $B$ times $\alpha_l/t$. Thus
\begin{equation*}
\begin{aligned}
 \mathbb E_P U
 &=\mathbb E[U(1+(U-1-\nu)/n)]+O(e^{-\epsilon n})\\
 &=1+2\nu-\nu(1+\nu)/n+O(e^{-\epsilon n}).
 \end{aligned}
\end{equation*}
Also $\mathbb E[V\mid l]=2m \alpha_l/t$, so $\mathbb E V=2m$, $\mathbb E UV=2m\mathbb E_P U$, and $\mathbb E U^2V=2mn+o(n)$.

The affine second-moment relation is determined by the pole and the maximally mixed input on the symmetric space. The latter gives the maximally mixed spin block by covariance. Writing $Q_l=l(l+2)/3$, we get
\[
\mathbb E[4J_z^2\mid l]=Q_l+
 \frac{4m^2-Q_n}{n^2-Q_n}(H_l-Q_l).
\]
The coefficient equals $-1/2-3/(2n)+O(n^{-2})$. Substitution gives
\[
\mathbb E[V^2\mid l]
 =\frac1{t^2}\left(L_*/t-L_*^2/n+O(1)\right)
 =\nu n+(\nu-1)U-U^2/n+O(1).
\]
The independent sign adds only a bounded term. Thus $\mathbb E UV^2=2n+o(n)$. Finally $\mathbb E V^3=6mn+o(n)$ because $V$ has mean $2m$ and variance $\nu n+1/t^2$, and its third centered moment is bounded. Indeed the two types of input bits contribute opposite third centered moments after independent bit flips, and their counts differ by $2m$.

For clarity, the leading joint fourth moments of $(U,V)/\sqrt n$ are those of independent standard normals. The marginal limit for $U$ follows from the binomial representation. For the joint assertion, on the stated window the local expansion of either base corner gives
\[
B=b_{n,l}\exp(-V^2/(2\nu n))(1+o(1))
\]
uniformly, with a positive factor independent of $V$. In fact the coefficient of $A^2$ in the log is $-(M_r)_{22}/2$, and replacing $l$ by $nt$ there changes the exponent by $O((\log n)^{3/2}/\sqrt n)$. Terms linear in $A$ are $o(1)$ for bounded $m$. Thus after restriction to the window the conditional law in each block has the same Gaussian limit by Riemann summation on a mesh $2/(t\sqrt n)$. All mixed moments up to degree four converge by the same Riemann sums and the concentration bounds, which give bounded higher scaled moments and negligible discarded tails.

\subsubsection{Evaluating the trial observable}

The linear term in the completed square is
\begin{equation*}
\begin{aligned}
 2\sum Cw
 &=2\sqrt{(1+1/n)^2-4c^2/n^2}
       \left(1+\frac{2c-\mathbb E_P U}{n}\right)\\
 &=2+\frac{4c-4\nu}{n}+\frac{-4c^2+4c-2}{n^2}+o(n^{-2}).
 \end{aligned}
\end{equation*}
For the quadratic term expand exactly
\[
w^2=1+\frac{2V}n+\frac{-2U^2+2UV}{n^2}
     +\frac{-2U^2V+4UV^2-2V^3}{n^3}
     +\frac{U^4-2U^3V+2UV^3-V^4}{n^4}.
\]
The degree-four numerator has expectation $o(n^2)$ by the joint limit. Using the other moments gives
\[
\sum B w^2=1+\frac{4m-2\nu}{n}+\frac{4-4m}{n^2}+o(n^{-2}).
\]
Combining the linear, quadratic and squared remainder terms, all dependence on $m$ cancels and we get
\[
2R_n(t)=1+\frac{2-2\nu}{n}-\frac2{n^2}+o(n^{-2})
 \qquad(t=t_0+O(1/n)).
\]
Thus for fixed real $h$,
\[
n^2[2R_n(t_0+h/n)-1]\longrightarrow 8\sqrt2\,h-2.
\]
Monotonicity and bracketing about $h=1/(4\sqrt2)$ prove the assertion. The crossing is unique because the ratio is nondecreasing in $t$ (by data processing), analytic on $0<t<1$ (by the positive definite Sylvester inverse), and nonconstant. $\square$

\section{Reproducing the arithmetic}\label{sec:8}

The main capacity bound can be checked directly using the two integer rays and the displayed matrix. The following alternative verification uses Pauli conjugations, so it does not rely on implementing the local update in the same way.

Index the rows and columns by three-bit strings. Put $a=26430389$ and $b=37500000$. For three-bit masks $f,g$, let $k$ be the number of positions in the union of their supports. For an arbitrary real matrix $M$, sum
\[
(b+3a)^{3-k}(b-a)^k\,(-1)^{g\cdot(i\oplus j)}
       M_{i\oplus f,j\oplus f}
\]
over all 64 ordered pairs $(f,g)$ for each $i,j$. This gives $\mathcal P(M)=(4b)^3D_t^{\otimes3}(M)$ by the Pauli error probabilities, with the phase of a Pauli word cancelling in conjugation. The two contractions $V^T\mathcal P(W)U$ and $U^T\mathcal P(W^TW+WW^T)U$ equal $8G$ and $8H$ respectively. Substitution gives 64 times the positive integer gap printed above. This verifies a particular observable without optimizing over observables.

For a separate check of the optimized ratio, set $B=\mathcal L(UU^T)$ and $E=\mathcal L(VU^T)$ as in the integer certificate. Solve $BX+XB=E$ over the rationals. The base is positive definite since the channel has a positive completely depolarizing component. Clearing denominators gives $BY+YB=cE$ for an integer matrix $Y$ and positive integer $c$. Inserting $Z=Y^T$ into (2) yields
\[
R=\frac{\operatorname{Tr}(Y^TE)}{c\,s\,V^TV}.
\]
The rational value agrees with the calculation in the permutation sectors. The integer matrix printed in the certificate is a rounded witness and need not attain this optimum.

Every certifying integer and rational number appears explicitly in Sections~\ref{sec:6} and~\ref{sec:8}; the accompanying verification archive (released alongside this paper, with SHA-256 digests in Appendix~\ref{app:archive}) provides four independent Python~3.10+ checks with assertions enabled. The first recomputes the printed certificate. The second and third evaluate the optimized ratio by rational elimination and by permutation sectors, respectively. The fourth checks the unperturbed crossing by integer substitution and compares both endpoints with the rational matrix calculation. All four use only the standard library. Run them from the directory containing the scripts and the certificate excerpt.

\begin{verbatim}
python3 verify_printed.py --test SECTION_TILTED.md
python3 tilted.py --test
python3 spin_three.py --test
python3 -B bracket.py --test
\end{verbatim}

For the unperturbed pair, the signs of the displayed quintic at $x=(70481340058505/10^{14})^2$ and $x=(70481340058506/10^{14})^2$ are respectively negative and positive, by integer substitution. The unique positive crossing in visibility is therefore strictly between $0.70481340058505$ and $0.70481340058506$. In particular the unperturbed pair does not certify the tilted point. The numerical search was used to select the rays. The proof of the bound uses only the strict integer inequality and the channel criterion.

\section{Discussion}\label{sec:9}

\subsection{Relation to prior public literature}

In the publicly accessible literature surveyed through December 13, 2026, we found no earlier public proof of (i) the general finite-dimensional equivalence between $Q(\mathcal{N}) = 0$ and the symmetrized-Schwarz hierarchy $2\Phi_n(Z)\Phi_n(Z)^\dagger \le \Phi_n(ZZ^\dagger + Z^\dagger Z)$ (together with the $\{0, 1/2, 1\}$ trichotomy and trace-preserving Weyl-inversion receiver), (ii) a dimension-free bidirectional one-way distillation guarantee $\min\{D_\to, D_\leftarrow\} \ge f(\delta) > 0$ for every strict CHSH violation $S(\omega) \ge 2 + \delta$ together with its Alice-only CP-filter and tensor-power binary-incompatibility-breaking equivalences, or (iii) positive unassisted quantum capacity of the qubit depolarizing channel at or beyond the one-use threshold $p_0 = 3(1-1/\sqrt{2})/4 \approx 0.2196699141$ of Yu~\cite{Yu26a}. Because several access-restricted priority records exist on public repositories whose contents cannot be inspected, priority relative to non-public records is unknown.

Our work builds directly on and connects several distinct threads in quantum information theory:
\begin{itemize}
\item \textbf{Symmetric-subspace encodings, Gaussian-mode transfer, and depolarizing thresholds.}
Following the classical progression of repetition, degenerate, and neural-network codes for the qubit depolarizing channel~\cite{BL20,DSS98,FW08,SS07} and the representation-theoretic framework of Bhalerao and Leditzky~\cite{BL25}, symmetric-subspace encodings produced a rapid 2026 series of improved depolarizing thresholds: Agarwal et al.~\cite[Section~4.1]{Aga26} reached positivity at total Pauli error $p_{\mathrm{err}} = 0.193971$ (threshold $\ge 0.193971$) numerically on the $n=45$ symmetric subspace; Krohn-Grimberghe~\cite{KG26} certified positivity at $p_{\mathrm{err}} = 0.194868$ (threshold $\ge 0.194868$) on $45$ copies via exact arithmetic; and Ahmed et al.~\cite[Theorems~5--6]{Ahm26} proved convergence in diamond norm on fixed excitation cutoffs from symmetric Dicke encodings of the qubit depolarizing channel to a one-mode Gaussian thermal-attenuator/loss--amplifier channel with $(\tau, y) = (t, (1-t^2)/t)$ in our Section~\ref{sec:2} units (matching our single-use depolarizing parameters $a = (1+t)/2$, $b = (1-t)/2$, $g = t$), achieving positivity at $p_{\mathrm{err}} = 0.2029161$ (threshold $\ge 0.2029161$) via numerical Gaussian coherent information. Subsequent work on symmetric codes and the limiting mode included a high-precision evaluation at $p_{\mathrm{err}} = 0.2072$ by Henry~\cite{Hen26} and computer-assisted positivity results at $p_{\mathrm{err}} = 0.20745$, $0.20835$, and $0.2085$ by Patel~\cite{Pat26}, Yu~\cite{Yu26d}, and Aharodni~\cite{Aha26}, respectively. Yu~\cite{Yu26a,Yu26b} then proved the reflected-signal, squeezed-probe, and Phragm\'en--Lindel\"of Gaussian input lemma showing $Q > 0$ throughout $|1-\tau| \le y < \tau$ (consistent with the exact antidegradability threshold $\eta_{\mathrm{AD}} = (2N_B+1)/(2N_B+2)$ of the thermal-attenuator upper bounds~\cite{FKG21,NAJ19,RMG18}) and combined it with both Ahmed et al.~\cite[Theorem~6]{Ahm26} and an independent qubit-channel transfer~\cite[Lemma~2]{Yu26a} to reach the one-use depolarizing threshold $p_{\mathrm{err}} < p_0 = 3(1-1/\sqrt{2})/4 \approx 0.2196699141$. Indeed, for a qubit-to-qubit channel $r \mapsto Ar + h$ with a pure input pole $n$ mapping to $dm$ ($0 < d < 1$) and orthonormal transverse frames $U, V$ at $n, m$, summing the two orthogonal Bloch tangent forms of Section~\ref{sec:6} gives $2R = \|V^T A U\|_F^2 + \|m^T A U\|^2/(1-d^2)$, so our single-use fixed-pole test matches Yu~\cite[Section~3, Lemma~2]{Yu26a}. Earlier, Yu~\cite{Yu26c} characterized symmetric-side-channel-assisted zero capacity $Q_{\mathrm{ss}}(\mathcal{N}) = 0$ via complete SLD comparisons between $\mathcal{N}$ and its complementary channel $\mathcal{N}^c$, and Zhu and Wang~\cite{ZW26} introduced complete observable shadowing as a sufficient condition for $Q = P = 0$. We claim neither the first Dicke-to-Gaussian transfer nor the first exact-arithmetic depolarizing certificate; rather, Section~\ref{sec:2} generalizes Gaussian extraction from the depolarizing-specific limit of~\cite{Ahm26} and the single-qubit fixed-pole transfer of~\cite{Yu26a} to an \emph{arbitrary} finite-dimensional block transition via two-copy phase cancellation and a trace-preserving Weyl-inversion receiver, eliminates the complementary channel to characterize unassisted $Q(\mathcal{N}) = 0$ exactly across all tensor powers, and unlocks three-use depolarizing witnesses strictly beyond~$p_0$.

\item \textbf{Bell nonlocality and entanglement distillation.}
Masanes~\cite{Mas06} established that asymptotic CHSH violation under two-sided stochastic filtering is equivalent to \emph{two-way} distillability $D_\leftrightarrow > 0$, while Y.-X.~Zhang~\cite{Zha26a} proved that every finite-dimensional two-way distillable state violates a Khot--Vishnoi Bell inequality on finitely many copies using joint projective measurements without postselection or communication; by contrast, Section~\ref{sec:4} characterizes \emph{one-way} distillability via a CHSH test after a successful sender-only operation. On the channel side, Y.~Zhang et al.~\cite{Zha20} exhibited activation of CHSH nonlocality by combining channels that individually break it, whereas Section~\ref{sec:4} relates the absence of a CHSH violation across every tensor power of a single channel to vanishing unassisted capacity. For \emph{one-way} distillation, the conditional-entropy bounds used in Arnon-Friedman and Bancal~\cite[Lemma~5 and Fig.~3]{AFB19} and in Zhu, Zhang, and Ma~\cite[Section~3.3, Eq.~(29)]{ZZM24} give no positive lower bound near the classical CHSH threshold (up to approximately $2.2$ in~\cite{AFB19}); our Section~\ref{sec:4} theorem instead proves an asymptotic, dimension-free positive one-way distillation rate on independent quantum copies for every $S > 2$. Separately, Farkas et al.~\cite{Far21} and Y.-X.~Zhang~\cite{Zha26b} showed that CHSH nonlocality alone is insufficient for standard device-independent secret-key protocols restricted to measured classical outputs; there is no conflict with Section~\ref{sec:4} because our one-way distillation protocol acts coherently on the underlying quantum copies rather than solely on classical measurement transcripts.
\end{itemize}

\subsection{Open problems}
We conclude with three open problems arising from our results.

\medskip
\noindent\textbf{Open Question 9.1 (Where does depolarizing capacity vanish?)}\par\nopagebreak\smallskip
\noindent Antidegradability proves $Q(\mathcal{D}_p) = 0$ for $p \ge 1/4$ ($t \le 2/3$), while Section~\ref{sec:6} certifies $Q(\mathcal{D}_p) > 0$ for all $p \le 0.22139222$, leaving the vanishing threshold bracketed in $(0.22139222, 1/4]$. Do higher-block ($n \ge 4$) genuinely multipartite witnesses push the positivity threshold all the way to $1/4$, or does $Q(\mathcal{D}_p)$ vanish strictly below the antidegradability point? Resolving this determines whether antidegradability characterizes zero quantum capacity for the qubit depolarizing channel.

\medskip
\noindent\textbf{Open Question 9.2 (Explicit quantitative rates for CHSH one-way distillation)}\par\nopagebreak\smallskip
\noindent Section~\ref{sec:4} proves that every finite-dimensional bipartite state with $S(\omega) \ge 2 + \delta$ admits a dimension-free one-way distillation rate $f(\delta) > 0$ computable in principle for rational $\delta$ via real quantifier elimination, but supplies no practical rate estimate as $\delta \downarrow 0$. What is the optimal asymptotic scaling of $f(\delta)$ (and of the analogous channel capacity floor $Q \ge c_0/N(\delta)$) as $\delta \downarrow 0$? A scaling law would quantify the asymptotic rate guaranteed by a small CHSH violation.

\medskip
\noindent\textbf{Open Question 9.3 (Computable block-length bounds for the quadratic witness)}\par\nopagebreak\smallskip
\noindent The quadratic criterion guarantees that $Q(\mathcal{N}) > 0$ is witnessed on some finite block $n$, and Section~\ref{sec:2} then produces a finite block of length $2Mn$ with strictly positive coherent information (to which outer quantum coding applies). Given input and output dimensions and a rational promise $\eta > 0$, does there exist a computable upper bound on the minimal witnessing block length $n$ for channels satisfying $Q(\mathcal{N}) \ge \eta$? If so, for algebraic channel data the finite-block polynomial tests would decide the promise problem $Q(\mathcal{N}) = 0$ versus $Q(\mathcal{N}) \ge \eta$.

\appendix
\section{Verification archive digests and numerical context}\label{app:archive}

\subsection{Accompanying verification archive digests (SHA-256)}

The nine files in the accompanying verification archive (all four scripts use the Python 3.10+ standard library only) have the following SHA-256 digests:

{\footnotesize\begin{itemize}
\item \texttt{SECTION\_TILTED.md}: \texttt{2e4f31fcffe49013728af5dc46b1c109c8eda2d177823d5efe93c65a63239ea0}
\item \texttt{verify\_printed.py}: \texttt{b27f9cb746edf40da8cadd04e068047374fa5f9cddad2d1c494ba838352e1171}
\item \texttt{verify\_printed.log}: \texttt{94a0f02eb23decd2fb0c34dc8ce8ef9e5788a353c8af43db528b0c17567e4c44}
\item \texttt{tilted.py}: \texttt{def09c2f37c3871bdfe662f7e82bfa1fedebf0f9b347eeb2b320544fc2ae0102}
\item \texttt{tilted.log}: \texttt{5812d4577f8e4c79cc7461a18097fc2fe7e5dee63005a72ab3799a92c3799c86}
\item \texttt{spin\_three.py}: \texttt{761e237bcf7df3aee0eabfb8dfbe2bbd68bf7ed827e1d14d15da778b73347c0d}
\item \texttt{spin\_three.log}: \texttt{77a64e287a5afa45fba17e51634afb84263586378bf3de2912ee56b2ae9a1fff}
\item \texttt{bracket.py}: \texttt{28645957667b7b1c0434afd9c5dee82f63d55de77b95aea3700630591a907c60}
\item \texttt{bracket.log}: \texttt{299bb05a30332176af8b8355a04002208774687a839b950443e63144ae265167}
\end{itemize}}

\subsection{Numerical context (non-certifying)}

All capacity and obstruction claims proved above rely exclusively on analytical derivations and the exact integer/rational checks in Sections 6.4--6.6 and 8. To confirm the asymptotic behavior of Section 7 numerically (double precision, non-certifying), evaluating the adjacent equatorial Dicke pairs $(|D_{\lfloor n/2\rfloor}^n\rangle, |D_{\lfloor n/2\rfloor+1}^n\rangle)$ at the sampled lengths $n \in \{1, 3, 5, 7, 9, 15, 25, 31, 51, 101, 201\}$ confirms that $n = 3$ achieves the smallest crossing among these sampled adjacent pairs (with no claim of global optimality across the family), that $n = 5, 7, 9, 15$ lie above $1/\sqrt{2}$ (below Yu's single-copy error threshold $p_0$), and that at $n = 201$ the rescaled deficit $n^2(1 - 2R_{201}(1/\sqrt{2})) \approx 1.92$ approaches the analytical limit $2$ of Section 7.2. Likewise, multi-start numerical searches across $n \in \{3, \ldots, 8\}$ were used purely to select the rational tilted rays of Section 6.5, and a follow-up numerical check of symmetric states through $n = 25$ at $t = 0.70481037$ found no sampled improvement; neither numerical search implies any upper bound on what larger blocks might achieve.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}